\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[margin=24mm,top=24mm,bottom=24mm,headheight=15pt,headsep=6mm,footskip=12mm]{geometry}
\usepackage{xcolor,fancyhdr,titlesec}
\usepackage{listings,upquote}
\definecolor{ink}{HTML}{163F64}
\definecolor{sea}{HTML}{08695F}
\definecolor{muted}{HTML}{475F73}
\usepackage[colorlinks,linktoc=all,linkcolor=ink,citecolor=sea,urlcolor=sea,pdftitle={Explicit ranges for both tails of the Riemann zeta function and Dirichlet L-functions of prime modulus}]{hyperref}
\titleformat{\section}{\Large\sffamily\bfseries\color{ink}}{\thesection}{.65em}{}
\titlespacing*{\section}{0pt}{0pt}{.65em}
\lstdefinestyle{verification}{
  language=Python,
  basicstyle=\linespread{1}\fontsize{9.2}{11.88}\selectfont\ttfamily,
  keywordstyle=\color{ink}\bfseries,
  stringstyle=\color{sea},
  commentstyle=\color{muted},
  showstringspaces=false,showspaces=false,keepspaces=true,upquote=true,
  columns=fullflexible,tabsize=4,breaklines=true,breakatwhitespace=true,
  breakindent=6em,breakautoindent=false,
  postbreak=\mbox{\textcolor{muted}{\tiny$\hookrightarrow$}\space},
  aboveskip=6pt,belowskip=3pt,numbers=none
}
\newcommand{\head}[1]{\par\medskip\noindent{\sffamily\bfseries\color{sea}#1}\enspace}
\newcommand{\PP}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\Px}{\mathbb P_X}
\newcommand{\Ex}{\mathbb E_X}
\newcommand{\R}{\mathbb R}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\ind}{\mathbf 1}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\at}{\asymp_\sigma}

\allowdisplaybreaks[1]
\newtheoremstyle{mythm}{7pt}{5pt}{\normalfont}{}{\color{ink}\sffamily\bfseries}{.}{.5em}{}
\theoremstyle{mythm}\newtheorem{thm}{Theorem}\newtheorem{prop}{Proposition}
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0pt}{2.3em}}
\renewcommand*\tableofcontents{%
  \par\noindent{\Large\sffamily\bfseries\color{ink}\contentsname}\par
  \begingroup
  \setlength{\parskip}{0pt}\normalfont\normalsize\advance\baselineskip by 0.6pt
  \renewcommand\@dotsep{5.2}%
  \@starttoc{toc}%
  \endgroup}
\makeatother
\newcommand{\tocgroup}[1]{\par\addvspace{9pt}%
  \noindent{\small\sffamily\bfseries\color{sea}#1}\par\nobreak\vspace{3pt}}
\newcommand{\tocpart}[1]{\addtocontents{toc}{\protect\tocgroup{#1}}}
\titleformat{\subsection}{\large\sffamily\bfseries\color{sea}}{\thesubsection}{.65em}{}
\titlespacing*{\subsection}{0pt}{1em}{.45em}
\newcounter{paperauthor}
\renewcommand{\author}[1]{%
  \stepcounter{paperauthor}%
  \expandafter\def\csname papername\thepaperauthor\endcsname{#1}}
\newcommand{\address}[1]{%
  \expandafter\def\csname paperaddress\thepaperauthor\endcsname{#1}}
\newcommand{\email}[1]{%
  \expandafter\def\csname paperemail\thepaperauthor\endcsname{#1}}

\author{Zikang Dong}
\address{1. School of Mathematical Sciences, Soochow University, Suzhou 215006, P. R. China}
\email{zikangdong@gmail.com}

\author{Qiyu Yang}
\address{2. School of Mathematics and Statistics, Henan Normal University, Xinxiang 453007, CHINA}
\email{qyyang.must@gmail.com}

\author{Shengbo Zhao}
\address{3. School of Mathematical Sciences, Key Laboratory of Intelligent Computing and Applications (Tongji~University), Ministry of Education, Tongji University, Shanghai 200092, China}
\email{shengbozhao@hotmail.com}

\author{Guang-Liang Zhou}
\address{4. Department of Applied Mathematics, Nanjing Forestry University, Nanjing 210037, People's~Republic~of~China}
\email{guangliangzhou@126.com}

\hypersetup{pdfauthor={Zikang Dong, Qiyu Yang, Shengbo Zhao, Guang-Liang Zhou}}
\newcommand{\byname}[1]{\csname papername#1\endcsname\textsuperscript{#1}}
\newcommand{\authorinfo}[1]{%
  \par\addvspace{5pt}\noindent
  {\sffamily\bfseries\color{ink}\csname papername#1\endcsname}%
  \hfill\href{mailto:\csname paperemail#1\endcsname}{\texttt{\csname paperemail#1\endcsname}}\par
  \noindent\hangindent=1.15em\hangafter=1\relax\csname paperaddress#1\endcsname\par}

\begin{document}
\thispagestyle{plain}
\pdfbookmark[1]{Contents}{contents}
\noindent{\small\sffamily\color{sea}\hfill 23 December 2026}\par\bigskip
\noindent{\LARGE\bfseries\color{ink}On the distribution of $\zeta(\sigma+it)$ and $L(\sigma,\chi)$\par}
\medskip
\noindent{\large\color{ink}\byname{1}\enspace\enspace
\byname{2}\enspace\enspace\byname{3}\enspace\enspace\byname{4}\par}
\medskip
{\color{ink}\hrule height .55pt}
\bigskip
\noindent
We give asymptotic expansions for the logarithms of both tail probabilities of
$|\zeta(\sigma+it)|$ on $[T,2T]$ and of $|L(\sigma,\chi)|$ over primitive
characters of prime modulus $q$. On the $1$-line the expansions hold up to
$\log_2 X+0.198$ for $X=T$ or $q$, and up to $\log_2 q+\log_3 q-0.93$
for all but a power-saving exceptional set of primes. For fixed $1/2<\sigma<1$
we obtain explicit multiples of $(\log X)^{1-\sigma}/\log_2 X$ and, for most
prime moduli, of $(\log q)^{1-\sigma}/(\log_2 q)^\sigma$. In a shorter range
we prove relative asymptotics for the probabilities themselves. All these
results are unconditional.
\bigskip
\tableofcontents
\clearpage
\tocpart{Main results}
\section{The two tails on the 1-line}\label{main}
\noindent
Fix a height $T$ or a prime $q$. We use the same two probabilities for both families,
taking $X=T$ or $X=q$ according to the row below.
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
$X$ & Value $V$ & Probability measure\\
\midrule
$T$ & $|\zeta(\sigma+it)|$ & $\mathrm dt/T$ on $[T,2T]$\\
$q$ & $|L(\sigma,\chi)|$ & uniform on the $q-2$ primitive characters modulo $q$\\
\bottomrule
\end{tabular}
\end{center}
A zero counts as a small value. We write $\log_j$ for the $j$-fold iterated logarithm.
We take $q$ to be an odd prime.

\medskip
\begin{thm}\label{onethm}
Let $\sigma=1$. Take either of the probabilities
\[
 \Px(V>e^\gamma\tau),\qquad
 \Px\left(V<\frac{\pi^2}{6e^\gamma\tau}\right).
\]
For every fixed $\varepsilon>0$, as $\tau\to\infty$ uniformly up to
\begin{equation}\label{oneend}
 {\color{ink}\displaystyle \tau\le \log_2 X+1+c_0+\log(4/3)-\varepsilon,}
\end{equation}
the negative logarithm of either probability equals
\begin{equation}\label{one}
 \frac{e^{\tau-1-c_0}}{\tau}
 \left(1+\frac{(1-c_0^2)/2-c_1}{\tau}
 +\frac{b_2}{\tau^2}+O_{\varepsilon}(\tau^{-3})\right).
\end{equation}
Here $I_0$ is the modified Bessel function and
\[
 c_j=\int_0^\infty
 \left(\log I_0(u)-u\ind_{u\ge1}\right)\frac{(\log u)^j}{u^2}\dd u.
\]
Section~\ref{onecalc} gives $b_2$ and the extension to every fixed order.
\end{thm}

\head{The endpoint.}
Section~\ref{analytic} gives two bounds for the degree required by the
polynomial tests. The simpler one gives
$1+c_0-\log(0.795)\simeq0.14009$. Keeping the variation in the angular
integral gives $1+c_0+\log(4/3)\simeq0.19836$.
In particular, by Section~\ref{checks}, both expansions hold for
\[
 \color{ink}\tau\le \log_2 X+0.198 .
\]

\head{Previous results.}
Granville and Soundararajan \cite[Theorems 1 and 3]{GS} treated both
tails up to $\log_2 X-20$. The error in their exponent contains
$(e^\tau/\log X)^{1/2}$, which stays positive and fixed when
$\tau-\log_2 X$ is fixed. Dong \cite[Theorem 1.1]{D1} gave a higher
order expansion for large values of $|\zeta(1+it)|$. Section~\ref{onecalc}
explains the difference in the first correction term.
It already matters at $\tau=\tfrac12\log_2 T$, where the extra error
$(e^\tau/\log T)^{1/2}$ in \cite{D1} is $o(\tau^{-2})$.
Here and in Theorems~\ref{twothm} and~\ref{typthm}, the expansion
is for the negative logarithm of the probability.

For the minimum, \cite{DYZZ} gives
$\min_{T\le t\le2T}|\zeta(1+it)|\le\zeta(2)e^{-\gamma}/(\log_2 T+0.62727)$.
At $\tau=\log_2 T+0.198$, Theorem~\ref{onethm} evaluates the negative
logarithm of the proportion of $t\in[T,2T]$ for which
$|\zeta(1+it)|<\zeta(2)e^{-\gamma}/\tau$.
\newpage

\section{Fixed real part in the strip}\label{stripthm}
For fixed $1/2<\sigma<1$ the main term uses just the integral
\[
 G_0=\int_0^\infty\frac{\log I_0(u)}{u^{1+1/\sigma}}\dd u .
\]
Write $k=1/\sigma-1$ and put, for $0<v\le1$,
\[
 h(v)=\left(\frac{v\int_0^1 (1-u^2)^k u^{-k}\dd u}
                   {\int_0^v (1-u^2)^k u^{-k}\dd u}\right)^{1/k},
 \qquad
 B_\sigma=\min\left\{\frac34,\,
 \frac1\pi\int_0^{\pi/2}
 \left.v(vh(v))'\right|_{v=\sin t}\dd t\right\}.
\]
\begin{thm}\label{twothm}
Take any fixed positive $c$ satisfying
\begin{equation}\label{cc}
 c<
 \left(\frac1{(1-\sigma)B_\sigma}\right)^{1-\sigma}
 \left(\frac{G_0}{\sigma^2}\right)^\sigma .
\end{equation}
Uniformly as $\tau\to\infty$ with
\[
 {\color{ink}\displaystyle \tau\le c\frac{(\log X)^{1-\sigma}}{\log_2 X},}
\]
each of the three probabilities
\[
 \Px(V>e^\tau),\qquad
 \Px(V<\zeta(2\sigma)e^{-\tau}),\qquad
 \Px(V<e^{-\tau})
\]
has negative logarithm equal to
\begin{equation}\label{strip}
 (1-\sigma)\tau
 \left(\frac{\sigma^2\tau\log\tau}{(1-\sigma)G_0}\right)^{\sigma/(1-\sigma)}
 \left\{1+\sum_{j=1}^J\frac{P_j(\log_2\tau)}{(\log\tau)^j}
 +O_{\sigma,c,J}\left(\left(\frac{\log_2\tau}{\log\tau}\right)^{J+1}\right)\right\}
\end{equation}
for every fixed integer $J\ge0$. The polynomials have degree at most $j$.
Section~\ref{stripcalc} gives the first two corrections and the recursion.
\end{thm}

\head{Two bounds for the degree.}
Write $\beta=1/(1-\sigma)$. Section~\ref{power} compares our estimate
with the one obtained by replacing $h(v)$ by $v^{1/k}$ and using the
simpler angular bound of Section~\ref{analytic}. It gives
\[
 B_\sigma<
 \min\left\{0.795,\frac{\beta}{\pi}\int_0^{\pi/2}(\sin t)^\beta\dd t\right\}.
\]
At $\sigma=3/4$ the right side is $0.75$, while
$B_{3/4}\simeq0.64655$. The corresponding limiting constants in
\eqref{cc} are $4.6122$ and $4.7865$ to four decimal places.
Section~\ref{checks} verifies that one may take
\[
 \color{ink}\tau\le4.78\,(\log X)^{1/4}/\log_2 X .
\]

\head{Precision in the strip.}
Lamzouri \cite[Theorem 1.1, Remark 1 and Theorem 4.5]{Lam}
obtained estimates on this scale for both tails of $\zeta$ and for
large Dirichlet $L$-values. For $\zeta$ the expansion in
\cite[Theorem 1.1]{Ds} contains the additional error
$((\tau\log\tau)^{1/(1-\sigma)}/\log T)^{\sigma-1/2}$.
At $\tau=c(\log T)^{1-\sigma}/\log_2 T$ this term tends to a positive
constant. The remainder in braces in \eqref{strip} tends to zero there
for each fixed $c$ satisfying \eqref{cc}.
\newpage

\section{A longer range for most prime moduli}\label{typical}
For $\sigma=1$ put $k=0$. For all $\sigma$ in this paper write
$f(t)=\log I_0(t)$, $m=f'$ and define
\[
 A_\sigma=
 \frac{\displaystyle\int_0^\infty
 \{t m(t)-f(t)-t m(t)\log m(t)\}\,\frac{\dd t}{t^{2+k}}}
 {\displaystyle\int_0^\infty\{t m(t)-f(t)\}\,\frac{\dd t}{t^{2+k}}}.
\]
The denominator is $1$ at $\sigma=1$ and $kG_0$ in the strip.
In Section~\ref{monoprice} we prove that $A_\sigma\ge 2/(1-k)$.

\begin{thm}\label{typthm}
Fix $1/2<\sigma\le1$, $0<\kappa<1/A_\sigma$ and
\[
 \color{ink}\kappa A_\sigma<\theta<1 .
\]
If $1/2<\sigma<3/5$ and $\kappa\ge(2\sigma-1)/(2-\sigma)$,
assume in addition that
\[
 \theta>1+\kappa-2\frac{2\sigma-1}{2-\sigma}.
\]
For $\sigma\ge3/5$ the condition $\kappa A_\sigma<\theta<1$
alone suffices. Under GRH it suffices for all $1/2<\sigma\le1$.

For each fixed order of the expansion, the following estimates hold
uniformly as $\tau\to\infty$ for all but $O(Q^\theta)$ primes
$Q<q\le 2Q$. The exceptional set is common to all the stated tails and
thresholds. The implied constant may depend on the fixed parameters and the order.

At $\sigma=1$, both tails have the expansion \eqref{one} for
\[
 {\color{ink}\tau\le\log_2 q+\log_3 q+1+c_0+\log\kappa.}
\]
For fixed $1/2<\sigma<1$ all three tails in Theorem~\ref{twothm}
satisfy \eqref{strip} for
\[
 {\color{ink}\tau\le
 \left(\frac{\kappa}{1-\sigma}\right)^{1-\sigma}
 \left(\frac{G_0}{\sigma^2}\right)^\sigma
 \frac{(\log q)^{1-\sigma}}{(\log_2 q)^\sigma}.}
\]

\end{thm}

\head{Counts at the endpoints.}
At equality in either range the negative logarithm is
$(\kappa+o(1))\log q$. Thus each event contains $q^{1-\kappa+o(1)}$
primitive characters. The threshold $\log_2 q+\log_3 q-0.93$
corresponds to $\kappa=e^{-1.93-c_0}$, allowed by Section~\ref{checks}.
Here we may take $\theta=0.9996$ since
$2.31611\exp(-0.93+0.08961)<0.9996$.

\head{Example in the strip.}
For $\sigma=3/4$, Section~\ref{checks} gives the admissible range
\[
 \color{ink}\tau\le 3.15\,(\log q)^{1/4}/(\log_2 q)^{3/4}.
\]
This gains a factor of order $(\log_2 q)^{1/4}$ over the individual
range. To illustrate the exceptional set at a different level, take
$\kappa=1/20$ at the same $\sigma$. Since $A_{3/4}<3.415$, the choice
$\theta=0.171$ is admissible unconditionally.

\head{Averaging over moduli.}
At the end of \cite[Section 7]{GS}, Granville and Soundararajan
discuss the joint average over primes and characters up to
$\tau=\log_2 Q+\log_3 Q-100$. Theorem~\ref{typthm} estimates
the distribution for each remaining modulus separately. Its longer ranges require
averaging in $q$ in the proof.
\newpage

\section{Relative asymptotics in a shorter range}\label{ratio}
Take $v=\gamma+\log\tau$ on the $1$-line and $v=\tau$ in the strip. Write
\[
 \Phi(v)=\Px(V>e^v),\qquad
 \Psi(v)=\Px(V<\zeta(2\sigma)e^{-v}).
\]
For independent $X_p$ uniform on the unit circle, set
\[
 Y=-\sum_p\log|1-X_pp^{-\sigma}|,\qquad K(r)=\log\E e^{rY}.
\]
Choose $r>0$ by $K'(r)=v$. Sections~\ref{onecalc} and \ref{stripcalc} show that
\[
 r\sim
 \begin{cases}
 e^{\tau-1-c_0},&\sigma=1,\\[2pt]
 \displaystyle
 \left(\frac{\sigma^2\tau\log\tau}{(1-\sigma)G_0}\right)^{\sigma/(1-\sigma)},
 &1/2<\sigma<1.
 \end{cases}
\]
\begin{thm}\label{ratioThm}
For each fixed $1/2<\sigma\le1$ there is a $b_\sigma>0$ such that,
for either individual family, uniformly as $v\to\infty$ with
\[
 \color{ink} r\le b_\sigma(\log X)^\sigma,
\]
one has
\begin{align*}
 \Phi(v)&\sim\PP(Y>v)
       \sim\frac{\exp(K(r)-rv)}{r\sqrt{2\pi K''(r)}},\\
 \Psi(v)&\sim\PP(Y<\log\zeta(2\sigma)-v)
       \sim\frac{\exp(K(r)-rv+2v)}{\zeta(2\sigma)(r-2)\sqrt{2\pi K''(r)}} .
\end{align*}
In particular $\Psi(v)/\Phi(v)\sim e^{2v}/\zeta(2\sigma)$.
\end{thm}

\head{The range in terms of $\tau$.}
These relative asymptotics apply for $\tau\le\log_2 X-C$ on the
$1$-line with $C$ sufficiently large, and for
$\tau\le c_\sigma(\log X)^{1-\sigma}/\log_2 X$ in the strip with
$c_\sigma>0$ sufficiently small. The constants are fixed as $X$ grows.
After decreasing $c_\sigma$ the same comparison applies to
$\Px(V<e^{-\tau})$ by replacing $v$ with $v+\log\zeta(2\sigma)$ in the
formula for $\Psi$.

\head{The ratio of the tails.}
The factor $r-2$ comes from an exact shift of the model saddle in
Section~\ref{change}. Since $r/(r-2)\to1$, the stated ratio follows.
We make no claim about its next term. The logarithmic expansions
in Theorems~\ref{onethm}--\ref{typthm} alone do not determine this ratio.

\head{Relative errors at a fixed fraction of the range.}
For comparison with the random model see
Lamzouri, Lester and Radziwi\l\l\ \cite[Theorem 1.2]{LLR} and
Dong, Wang and Zhang \cite[Theorem 1.2]{DWZ}. On the $1$-line the
latter estimate contains the factor
$e^\tau\log_2 q/(\tau\log q)$, which tends to $e^{-C}$ at
$\tau=\log_2 q-C$. More generally, smoothing with a frequency cutoff
of order $(\log X)^\sigma$ leaves an error of order
$r/(\log X)^\sigma$ after normalisation.

Section~\ref{cloudintro} uses translations to reach every fixed
multiple of $r$ with the same constant $b_\sigma$. This gives a
relative error tending to zero. The proof is independent of the
polynomial bounds used for the logarithmic expansions.
\newpage

\tocpart{The Euler product and its rate function}
\section{An exact identity for the model}\label{change}
For the proof put $B=\zeta(2\sigma)$ and $D=\log B$. Let the $X_p=e^{i\theta_p}$ be independent and uniform on the unit circle and set
\[
 Z=\prod_p |1-X_pp^{-\sigma}|^{-1},\quad
 Y=\log Z=\sum_p Y_p,\quad Y_p=-\log |1-X_pp^{-\sigma}| .
\]
The real variables $Y_p$ are centred, by the power series for the logarithm, and
$|Y_p|\ll_\sigma p^{-\sigma}$. Hence the series converges almost surely and in
$L^2$. For complex $s$, $M(s)=\E e^{sY}$ is entire since each local expectation is
$1+O_{\sigma,R}(p^{-2\sigma})$ for $|s|\le R$. Uniform integrability follows by
using the same bound with $2\Re s$. Write
\[
 K(r)=\log M(r),\quad r\in\R,\qquad
 Q(v)=\PP(Y>v),\qquad Q_*(v)=\PP(Y<D-v).
\]

\begin{prop}\label{dual}
For every real $v$ one has
\begin{equation}\label{duality}
 M(s)=B^{s-1}M(2-s),\qquad
 Q_*(v)=\frac{1}{B}\E\!\left(e^{2Y}\ind_{Y>v}\right).
\end{equation}
Equivalently, the law of $D-Y$ has density $e^{2y}/B$ with respect to the law of $Y$.
\end{prop}
\begin{proof}
For $b=p^{-\sigma}$, the map $w=(b-z)/(1-bz)$ is an involution of the circle.
It satisfies
\[
 |1-bw|=\frac{1-b^2}{|1-bz|},\qquad
 |\dd\arg w|=\frac{1-b^2}{|1-bz|^2}|\dd\arg z|.
\]
Thus $Y_p(w)=D_p-Y_p(z)$ with $D_p=-\log(1-b^2)$, and the Jacobian is
$e^{2Y_p(z)-D_p}$. A change of variables, followed by multiplication over $p$,
gives the first identity. Since $M(2)=B$ and $B^s M(-s)=M(2+s)/B$,
uniqueness of characteristic functions gives the second.
\end{proof}

\head{Computing the transform.}
The moments needed for the saddle point can be evaluated as
\[
 M(s)=\prod_p\sum_{k=0}^{\infty}
 \frac{((s/2)_k)^2}{(k!)^2 p^{2k\sigma}},
 \qquad (w)_0=1,\quad (w)_k=w(w+1)\cdots(w+k-1).
\]
Indeed, expand $(1-p^{-\sigma}X_p)^{-s/2}$ and the factor with $\overline{X_p}$.
Averaging on the circle retains exactly the terms with equal indices.

\head{Matching the saddles.}
For the variable $D-Y$ the log moment is $K(r+2)-D$.
Consequently if $K'(r)=v$ with $r>2$, its saddle at $v$ is $r-2$, with the
same variance as the upper saddle. By \eqref{duality}, the $(r-2)$-tilted law of
$D-Y$ is precisely the $r$-tilted law of $Y$. The rate functions are
\[
 I(v)=rv-K(r),\qquad I_*(v)=I(v)-2v+D .
\]

\head{Local estimates.}\label{density}
Use $\dd\PP_r=e^{rY-K(r)}\dd\PP$ and write $v=K'(r)$, $s_r^2=K''(r)>0$.
The coordinates remain independent. For $r\ge3$ let $R=r^{1/\sigma}$ and
$m_R=R/\log R$. Then
\begin{equation}\label{var}
 s_r^2\at m_R/r^2,\qquad
 \sum_p\E_r|Y_p-\E_rY_p|^3\ll_\sigma m_R/r^3 .
\end{equation}
Indeed, with $b=p^{-\sigma}$ the distance below the local maximum is
$\frac12\log(1+2b(1-\cos\theta)/(1-b)^2)\at b\theta^2$ on $[-\pi,\pi]$.
For $rb\ge1$ the normalising integral after removing the maximum is
$\at(rb)^{-1/2}$. Gaussian integration bounds the $j$th absolute centred
moment by $O_{\sigma,j}(r^{-j})$. For $rb<1$ it is $O_j(b^j)$, with a
constant depending also on $\sigma$. Sum these estimates for $j=2,3$ by the
prime number theorem. Primes in $[2R,4R]$ give the matching variance lower bound
since their tilted densities are bounded below and the first cosine coefficient is $b$.
The same estimates hold for $-Y_p$ with angle measured from $\pi$,
and for either sign of $b\cos\theta$. In particular
$m'(t)\ll\min(1,t^{-2})$ and $1-m(t)\ll1/t$.
\newpage
\section{The rate on the 1-line}\label{onecalc}
Write $f(u)=\log I_0(u)$, $\ell=\log r$ and $a=1+c_0$.
For every fixed $J\ge0$ we have
\begin{equation}\label{K1}
 \frac{K(r)}r=\gamma+\log\ell+
 \sum_{j=0}^J\frac{c_j}{\ell^{j+1}}+O_J(\ell^{-J-2}).
\end{equation}
For $p\le\sqrt r$, the local estimates in Section~\ref{change} bound
both $\log\E e^{rY_p}+r\log(1-1/p)$ and $f(r/p)-r/p$ by $O(\log r)$
in absolute value. For $p>\sqrt r$ the replacement
$Y_p=p^{-1}\cos\theta+O(p^{-2})$ costs $O(\sqrt r)$ in total.
Thus, with $h(u)=f(u)-u\ind_{u\ge1}$,
\[
 K(r)=r\sum_{p\le r}\log(1-1/p)^{-1}+\sum_p h(r/p)+O(\sqrt r\log r).
\]
The first sum gives $r(\gamma+\log\ell)$ up to $O(re^{-c\sqrt\ell})$.
At zero $h(u)\ll u^2$ and $h'(u)\ll u$. At infinity $h(u)\ll\log(2u)$
and $h'(u)\ll1/u$ in absolute value. The primes outside
$[\sqrt r,r^{3/2}]$ thus cost $O(\sqrt r\log r)$ in the second sum.
Partial summation on either side of $r$ gives
\[
 \sum_p h(r/p)=r\int_{r^{-1/2}}^{r^{1/2}}
 \frac{h(u)}{u^2(\ell-\log u)}\dd u+O(re^{-c\sqrt\ell}).
\]
Expanding the denominator and extending the integrals proves \eqref{K1}.
Since $K(r)/r\to\infty$ and $K''>0$, there is a unique positive saddle for $v>0$.

\head{Maximisation.}
Put $v=\gamma+\log\tau$, $\ell=\tau-a+w$ and $y=w-a$.
Uniformly for $|w|\le1$,
\begin{align*}
 \frac{rv-K(r)}{e^{\tau-a}/\tau}
 &=e^w\{1-w+H_1(y)/\tau+H_2(y)/\tau^2+O(\tau^{-3})\},\\
 H_1(y)&=y^2/2+c_0y-c_1,\qquad
 H_2(y)=-y^3/3-c_0y^2+2c_1y-c_2 .
\end{align*}
The leading term has a unique maximum at zero with curvature $-1$.
Comparison at $w=\pm1$ and concavity in $r$ localise the exact maximum
to this interval, with $w=o(1)$. Maximising the finite expansion
changes the maximum value by at most the uniform remainder.
Writing $b_1=H_1(-a)$, the maximiser of the truncation is
$(b_1-1)/\tau+O(\tau^{-2})$ since $H_1'(-a)=-1$. Hence
\[
 b_1=H_1(-a)=(1-c_0^2)/2-c_1,\qquad
 b_2=a^3/3-c_0a^2-2ac_1-c_2+(b_1-1)^2/2 .
\]
At every fixed order the nonzero curvature determines the successive
coefficients from the derivative of the finite expansion alone.

\head{The first correction in \cite{D1}.}
We refer to arXiv:2110.03293v2 and use the standard $I_0$.
With $l=\log2$, the cutoff at $2$ in (1.5) there gives
\[
 C_0=c_0+l,\quad C_1=c_1-lc_0-l^2/2,\quad
 2e^{\tau-1-C_0}=e^{\tau-a}.
\]
Theorem 1.1 there gives $2(1+C_0-C_1)$ for the first coefficient.
It differs from $b_1$ since $C_1<0$ by (1.5) there and $C_0>-1$ by
Section~\ref{checks}.
To compare the algebra after (5.21), write $x=\log\kappa$ and
$\tau=x+u_0+u_1/x+O(x^{-2})$ with $u_0=1+C_0$.
The coefficient of $x^{-2}$ in $\log(\tau/x)$ is $u_1-u_0^2/2$.
Combining (5.19) and (5.21) gives constant term $u_0-C_0=1$ in
braces. Expanding the prefactor $2\kappa/x$ then gives
\[
 (u_0-u_1)+(u_1-u_0^2/2-C_1)=(1-C_0^2)/2-C_1=b_1 .
\]
\newpage

\section{The rate in the critical strip}\label{stripcalc}
In this section put $\ell=\log r$, $R=r^{1/\sigma}$ and $\alpha=1/d=(1-\sigma)/\sigma$.
Define the logarithmic moments and the constant used in the calculation by
\[
 G_j=\int_0^\infty f(u)\frac{(\log u)^j}{u^{1+1/\sigma}}\dd u,\quad
 k_\sigma=\frac{(1-\sigma)G_0}{\sigma^2}.
\]
For every fixed $J\ge0$,
\begin{equation}\label{Kstrip}
 K(r)=r^{1/\sigma}\left\{\sum_{j=0}^J\frac{G_j}{\ell^{j+1}}
              +O_{\sigma,J}(\ell^{-J-2})\right\}.
\end{equation}
In fact $K(r)=\sum_p f(r/p^\sigma)+O_\sigma(r)$, since the terms beyond the first
harmonic cost at most $O_\sigma(r\sum_p p^{-2\sigma})$. The ranges $p<R^{1/2}$
and $p>R^{3/2}$ contribute $O_\sigma(rR^{(1-\sigma)/2}+r^2R^{3(1-2\sigma)/2})$,
a power saving. On the remaining interval use the prime number theorem and
$f'(u)\ll\min(u,1)$. With $u=r/x^\sigma$ the main integral becomes
\[
 R\int_{r^{-1/2}}^{r^{1/2}}\frac{f(u)u^{-1-1/\sigma}}{\ell-\log u}\dd u .
\]
The error is $O_\sigma(Re^{-c_\sigma\sqrt\ell})$. All absolute logarithmic moments
converge, so geometric expansion proves \eqref{Kstrip}. It also gives $K(r)/r\to\infty$,
which implies existence and uniqueness of the positive saddle for $v>0$.

\head{A recursion by maximisation.}
Write $x=\log v$, $\beta=\log x-\log k_\sigma$, $g_j=G_j/G_0$ and
$r_0=(vx/k_\sigma)^d$. Substitution of $r=r_0e^w$ gives the following series for
$(rv-K(r))/(v r_0)$, to be expanded in $1/x$.
\begin{equation}\label{coeff}
 e^w-\sigma e^{w/\sigma}
 \sum_{j=0}^J\frac{g_j(\alpha/x)^j}
 {(1+(\beta+\alpha w)/x)^{j+1}}
 +O_{\sigma,J}(x^{-J-1}).
\end{equation}
The leading function has its maximum $1-\sigma$ at $w=0$ and second derivative
$-\alpha$ there. As in Section~\ref{onecalc}, comparison at $\pm1$ localises the
maximum and implies $r/r_0\to1$. In the expansion $\sum F_j(w)x^{-j}$ the next two
terms have coefficients
\begin{align*}
 F_1(w)&=\sigma e^{w/\sigma}(\beta+\alpha w-\alpha g_1),\\
 F_2(w)&=-\sigma e^{w/\sigma}
 \left((\beta+\alpha w)^2-2\alpha g_1(\beta+\alpha w)+\alpha^2 g_2\right).
\end{align*}
Set $w=\sum_{j=1}^J w_j x^{-j}$ in the derivative of the finite series and
equate coefficients. The new unknown at each step has coefficient $-\alpha$.
Substituting back and dividing by $1-\sigma$ gives $P_j$, of degree at most $j$
in $\log x$. The expansion error after collecting powers is
$O_{\sigma,J}(((1+|\beta|)/x)^{J+1})$, also bounding the error in the maximum.
In particular $P_1(\log x)=d\beta-g_1$ and
\[
 P_2(\log x)=
 \frac{1}{1-\sigma}\left\{\frac{(\beta-\alpha g_1+1-\sigma)^2}{2\alpha}
 -\sigma(\beta^2-2\alpha g_1\beta+\alpha^2g_2)\right\}.
\]
A bounded translation of $v$ preserves every fixed order in \eqref{strip}
since $I'(v)=r(v)$ and $I(v)\sim(1-\sigma)vr(v)$.
\newpage
\tocpart{Two ways to control the test polynomials}
\section{The cost of a polynomial on one block}\label{analytic}

Put $f(t)=\log I_0(t)$, $m=f'$ and $J(x)=\sup_{t\ge0}(tx-f(t))$ for
$0\le x\le1$. The first two derivatives of $f$ are the mean and variance
of $\cos\theta$ under density proportional to $e^{t\cos\theta}$.
Thus $m$ increases from $0$ to $1$, $a(x):=J'(x)=m^{-1}(x)$ for $0<x<1$,
and $J''\ge1$. Set $a(0)=0$ and $J(1)=+\infty$.
For $0\le b<1$ define
\[
 d(b)=\frac1\pi\int_0^{\pi/2} b\sin\theta\,a(b\sin\theta)\dd\theta,
 \qquad b(z)=d^{-1}(z).
\]
The same letter $d$ without an argument denotes a nonnegative degree
per prime. With $\operatorname{arcosh}_+(y)=\operatorname{arcosh}(\max(1,y))$,
let
\[
 U_d(x)=2\int_0^d\operatorname{arcosh}_+\!\left(\frac{x}{b(z)}\right)\dd z,
 \quad H_\lambda(x)=\sup_{d\ge0}\{U_d(x)-\lambda d\},
 \quad F_\lambda(t)=\sup_{0\le x\le1}\{tx-H_\lambda(x)\}.
\]
Here $x\in[0,1]$, $t,\lambda\ge0$. The variable $\lambda$ measures the cost
of spending one extra degree. The relevant total cost is an integral over
the prime scales.

\begin{prop}\label{prop:blockcost}
The map $d\mapsto U_d(x)$ is increasing in the weak sense and concave.
We have $U_{d(b)}(x)=J(x)$ for $x\le b$, and for $b<x<1$,
\[
 U_{d(b)}(x)\le J(b)+a(b)(x-b)\le J(x)-\tfrac12(x-b)^2.
\]
In particular $H_0=J$, $F_0=f$. For $\lambda\ge0$ one has
\[
 \Delta_\lambda:=\int_0^\infty\frac{F_\lambda(t)-f(t)}{t^2}\dd t\ge0,
 \qquad 1-e^{-\Delta_\lambda}\le \tfrac34\lambda,
 \qquad \int_0^\infty\frac{d(m(t))}{t^2}\dd t\le0.742.
\]
\end{prop}

\begin{proof}
\emph{Bounds for the inverse mean.}
The function $g(x)=(1-x^2)a(x)/x$ decreases from $2$ and is at least $1$.
Indeed, integration by parts in the angular integral gives
$m'(t)=1-m(t)^2-m(t)/t$. Differentiating $g(m(t))$ shows that its
derivative is nonpositive precisely when $t\ge h(m(t))$ with
$h(x)=2x/(1-x^4)$. This holds strictly for small positive $t$ since
$m(t)=t/2-t^3/16+O(t^5)$. At a first equality, with $x=m(t)$, we would have
\[
 h'(x)m'(t)=\frac{1+3x^4}{(1+x^2)^2}<1,
\]
which precludes contact. The lower bound follows from $g(x)\ge2/(1+x^2)$.
Inserting $x/(1-x^2)\le a(x)\le 2x/(1-x^2)$ into the defining integral gives
\[
 \tfrac12\big((1-b^2)^{-1/2}-1\big)\le d(b)\le(1-b^2)^{-1/2}-1.
\]
Thus $d(b)$ increases strictly onto $[0,\infty)$, $b(z)\asymp\sqrt z$ at
zero, and the integral defining $U_d$ converges. Concavity in $d$ follows
from the decreasing integrand.

\emph{Inverting the integral.}
For $\lambda>0$ write $s=\tanh(\lambda/2)$ and $C=\sqrt{1-s^2}$.
Maximization gives $H_\lambda(x)=U_{d(Cx)}(x)-\lambda d(Cx)$.
Differentiation cancels the endpoint terms, giving
\[
 H_\lambda'(x)=2\int_0^C\frac{d'(xy)}{\sqrt{1-y^2}}\dd y
 =\frac{2s}{\pi}\int_0^C
 \frac{v\,a(xv)}{(1-v^2)\sqrt{C^2-v^2}}\dd v .
\]
For the second equality, insert the derivative of $d$, put
$v=y\sin\theta$ and interchange integrals. The coefficient of
$\frac{d}{dv}(v a(xv))$ is $2/\pi$ times
\[
 v\int_v^C\frac{\dd y}{y\sqrt{y^2-v^2}\sqrt{1-y^2}}
 =\arctan\frac{\sqrt{C^2-v^2}}{sv}.
\]
The identity follows by setting $y^2=v^2+(1-v^2)\sin^2 u$.
Integration by parts yields the formula. In particular $H_\lambda$ is
convex. At $C=1$ the arctangent becomes $\pi/2$, giving
$2\int_0^1 d'(xy)(1-y^2)^{-1/2}\dd y=a(x)$ for $x<1$.
Integration from zero gives $U_{d(x)}(x)=J(x)$, by the same derivative
formula with $\lambda=0$ (or by monotone convergence).
For $x>b$ the function $U_{d(b)}(x)$ is concave in $x$ with right derivative
$a(b)$ at $b>0$, by differentiation under the integral and passage to the
endpoint. This gives both pointwise bounds, including $b=0$ directly.

\par\medskip\noindent\emph{The loss from the degree constraint.}
Convexity gives $F_\lambda(t)=\int_0^1(t-H_\lambda'(x))_+\,dx$,
with the corresponding identity for $f$ at $\lambda=0$.
Since $H_\lambda'\le a$, Tonelli's theorem gives
\[
 \Delta_\lambda=\int_0^\infty\frac{F_\lambda(t)-f(t)}{t^2}\,dt
 =\int_0^1\log\frac{a(x)}{H_\lambda'(x)}\,dx .
\]
We prove
\[
 1-\exp(-\Delta_\lambda)\le\tfrac34\lambda,\qquad
 \limsup_{\lambda\downarrow0}\frac{\Delta_\lambda}{\lambda}<0.742 .
\]
The saving comes from retaining the variation of
$G(y)=(1-y)a(\sqrt y)/\sqrt y$ inside the angular integral.

\par\medskip\noindent\emph{A lower bound for the logarithmic derivative.}
The Bessel differential equation gives
\[
 2yG'/G=1/(G-1)-(1+y)/(1-y),\qquad G(y)=2-y+O(y^2)
 \quad(y\downarrow0).
\]
We use a polynomial $p$ with the following bounds on $[0,1]$,
whose rational verification is given below.
\begin{align*}
 &0.49<p<0.9,\qquad p'<0.76,\qquad p(0)=0.498955,\\
 &1-(y^2-y+2)p+y(y+3)(1-y)p^2
    -2y^2(1-y)^2p^3-y(1-y)^2p'>0 .
\end{align*}
Write $L=1+y-2y(1-y)p>0$ and $V=1+(1-y)/L$.
The last polynomial is $(-V'-pV)L^2/2$.
Near zero $G>V$ since $V'(0)=-2+2p(0)<-1$.
At a first equality in $(0,1)$ the differential equation would give
$G'=-pV>V'$. Thus $G>V$ on $(0,1)$, whence $-G'/G\ge p$.

For $0\le u\le y\le1$ put
\[
 Q(y,u)=\int_0^1 p(u+v(y-u))\,dv,\qquad
 A(y,u)=\sum_{j=1}^4\frac{(y-u)^{j-1}Q(y,u)^j}{j!}.
\]
Integrating the logarithmic derivative yields
$G(u)/G(y)\ge1+(y-u)A(y,u)$.
We have $0.49\le A\le e^{0.9}-1<1.46$ and
$A_u\le0.38e^{0.9(y-u)}<0.95$, since $Q_u\le0.38$.
In particular
\[
 \frac{d}{dz}\big(zA(y,yz)\big)
 \le 1.46+0.38z e^{0.9(1-z)}\le1.85\qquad(0\le z\le1).
\]

\par\medskip\noindent\emph{The angular integral.}
Take $\lambda>0$, $s=\tanh(\lambda/2)$, $C=\sqrt{1-s^2}$,
$y=x^2$, $r=\sqrt{1-y}$ and $w=\sqrt{1-C^2y}$.
Brackets denote the uniform average over $0\le\theta\le\pi/2$.
Write $z=\sin^2\theta$ and $z_w=z/(z+w^2(1-z))$.
Substituting $v=C\sin\theta$ in the formula for $H_\lambda'$
and using the preceding bound gives
\begin{align*}
 \frac{H_\lambda'(x)}{a(x)}
 &=s C^2(1-y)
 \left\langle\frac{z\,G(C^2yz)/G(y)}{(1-C^2z)(1-C^2yz)}\right\rangle\\
 &\ge (1-s/w)(1+sD_s(y)),\\
 D_s(y)&=y w(w+s)\left\langle\frac{zA(y,C^2yz)}{1-C^2yz}\right\rangle
       =y(w+s)\langle z_w A(y,C^2y z_w)\rangle .
\end{align*}
Here the constant term follows by partial fractions and
$\langle(1-hz)^{-1}\rangle=(1-h)^{-1/2}$.
The last identity uses the change of angle $\tan\phi=w\tan\theta$.
Also $\langle z_w\rangle=1/(1+w)$.

For $0<s\le1/6$ write $B(y)=y\langle z_r A(y,yz_r)\rangle$.
We claim
\[
 D_s(y)\ge(r+s)B(y)-s^2 E(y),\qquad
 E(y)=1.85(1-r)^2+0.95\,y\frac{r+1/6}{1+r}.
\]
Indeed, decrease the outside factor $w+s$ to $r+s$.
Changing $C^2$ to $1$ in $A$ costs at most
$0.95s^2y^2(r+s)/(1+w)$ by the bound on $A_u$.
Replacing $z_w$ by $z_r$ costs at most
\[
 1.85y(r+s)\langle z_r-z_w\rangle
 =1.85y(r+s)\frac{ys^2}{(w+r)(1+w)(1+r)}
 \le1.85s^2(1-r)^2 ,
\]
as $w\ge\max(r,s)$. The integral of $E(x^2)$ over $[0,1]$ is
\[
 1.85(5/3-\pi/2)+0.95\big(\pi/4-2/3+(1-\pi/4)/6\big)<0.33 .
\]
We use the three elementary integrals verified below, with $y=x^2$.
\[
 \int_0^1 rB\,dx>0.0883,\quad
 \int_0^1 B\,dx>0.1588,\quad
 \int_0^1(r+1/6)^2 B^2\,dx<0.0276 .
\]
Since $\log(1+v)$ is $1$-Lipschitz on $v\ge0$ and is at least
$v-v^2/2$ there, it follows that
\[
 \int_0^1\log(1+sD_s(x^2))\,dx
 \ge 0.0883s+0.145s^2-0.33s^3.
\]
For arbitrary $0<s<1$, the bound $A\ge0.49$ gives
$D_s\ge0.49yr/(1+r)$. Using $\log(1+v)\ge v/(1+v)$ at
$v=0.49syr/(1+r)\le0.245$ gives the simpler lower bound
$0.39s(\pi/4-2/3)$ for the same integral.

\par\medskip\noindent\emph{Completion of the estimate.}
Put $D(\lambda)=-\int_0^1\log(1-s/w)\,dx$.
Then $D(0)=0$ by dominated convergence, using
$1-s/w=C^2(1-y)/(w(w+s))$. Differentiation gives
\[
 D'(\lambda)=\tfrac12\int_0^1(1/w+s/w^2)\,dx
 =\frac{\arccos s+s\operatorname{arctanh} C}{2C}\le1 .
\]
Indeed $2C-\arccos s-s\operatorname{arctanh} C$ vanishes at $s=1$
and its derivative in $s$ is $2\tanh(u/2)-u\le0$ for
$u=\operatorname{arctanh} C$.
For $0<\lambda\le1/3$, the numerator divided by two is at most
$\pi/4+(\lambda/4)(\log(4/\lambda)-1)<1$, by
$\arccos s\le\pi/2-s$ and monotonicity of
$s(\log(2/s)-1)$ for $0<s\le1/6$.
Since $1/C=\cosh(\lambda/2)\le1+0.13\lambda^2$, integration gives
\[
 D(\lambda)/\lambda\le
 \pi/4+(\lambda/8)(\log(4/\lambda)-1/2)+0.044\lambda^2 .
\]
Subtracting the integrated correction from $D$ proves
$\limsup_{\lambda\downarrow0}\Delta_\lambda/\lambda
\le\pi/4-0.0883/2<0.742$.
Using $\lambda/2-\lambda^3/24\le s\le\lambda/2$
and the first three terms of $-\log(1-3\lambda/4)$ gives
\[
 \frac{\Delta_\lambda+\log(1-3\lambda/4)}{\lambda}
 \le -0.00875+\frac{\lambda}{8}\big(\log(4/\lambda)-3.04\big)
          -0.049\lambda^2<0 .
\]
For the last inequality, take $h=0.066$ and bound
$-\lambda^2$ by $h^2-2h\lambda$.
The last two terms are then at most
$0.049h^2+\tfrac12 e^{-4.04-0.784h}<0.00857$.
At $\lambda=1/3$ we also have
$D(\lambda)-0.39s(\pi/4-2/3)<0.284<-\log(3/4)$.
For $1/3\le\lambda<4/3$ this comparison with $-\log(1-3\lambda/4)$
persists since its derivative is at least one, whereas $D'\le1$.
For $\lambda\ge4/3$ the asserted estimate is immediate.

\par\medskip\noindent\emph{Finite checks for the polynomial.}
For the code see \hyperref[app:code]{Appendix~A}. Take $p(y)=10^{-6}\sum_{j=0}^{20}p_jT_j(2y-1)$,
where $T_j$ is the Chebyshev polynomial of the first kind.
In order from $j=0$ the coefficients are
\[
\begin{aligned}
 (&639011,39585,-163778,-64150,18844,31170,11184,\\
  &-5274,-8296,-3718,860,2314,1410,33,-679,\\
  &-634,-265,33,120,56,-41).
\end{aligned}
\]
Here are exact arithmetic instructions and bounds for each check.
For each polynomial $q$ in the first row below, let $n=\deg q$.
For $0\le i<256$ write $q((i+z)/256)=\sum b_j z^j$.
Compute $\sum_{j=0}^k b_j\binom{k}{j}/\binom{n}{j}$ for
$0\le k\le n$. These are the Bernstein coefficients, so their minimum
bounds $q$ below. With $R=(-V'-pV)L^2/2$, the results are
\[
\begin{array}{c|rrrr}
 q &p-0.49 &0.9-p &0.76-p' &R\\ \hline
 (i,k)\text{ attaining the minimum} &(255,20)&(169,8)&(119,17)&(135,44)\\
 \text{strict lower bound}&0.0077&0.0144&0.0010&0.00015 .
\end{array}
\]
For the three integrals expand $uA(y,u)$.
To obtain $B(y)=r\langle yzA(y,yz)/(1-yz)\rangle$, replace every
monomial $y^j u^k$ by
\[
 y^j\left(1-r\sum_{\ell=0}^{k-1}\binom{2\ell}{\ell}(y/4)^\ell\right).
\]
This follows by summing a geometric progression and taking the angular
average. Expand $rB$, $B$ and $(r+1/6)^2B^2$ and replace $y^j r^k$
by $M_{j,k}=\int_0^1 x^{2j}(1-x^2)^{k/2}\,dx$, using
\[
 (M_{0,k})_{k=0}^4=(1,\pi/4,2/3,3\pi/16,8/15),\qquad
 M_{j+1,k}=\frac{2j+1}{2j+k+3}M_{j,k}.
\]
In the same order, the results lie in
$(0.08834,0.08835)$, $(0.15898,0.15900)$ and $(0.02352,0.02353)$.
All operations up to the final substitution of $\pi$ use rational
coefficients. To check both endpoints, use the first $300$ terms of
each arctangent series in
$\pi=16\arctan(1/5)-4\arctan(1/239)$ with the alternating series
error bound.

At $\lambda=0$ the maximizing degree need not be unique. For
$0<x<1$ and $\lambda>0$, testing at $d(x)$ and using optimality at
$d(Cx)$, where $C=1/\cosh(\lambda/2)$, gives
\[
 d(Cx)\le\frac{J(x)-H_\lambda(x)}{\lambda}\le d(x).
\]
Both endpoints tend to $d(x)$. Testing $F_\lambda(t)$ at $x=m(t)$
now gives $\liminf_{\lambda\downarrow0}(F_\lambda(t)-f(t))/\lambda
\ge d(m(t))$. Fatou's lemma yields
\[
 \int_0^\infty d(m(t))\frac{dt}{t^2}
 \le\liminf_{\lambda\downarrow0}\Delta_\lambda/\lambda<0.742 .
\]

\end{proof}

\head{A comparison using only the first angular term.}
Dropping the factor $1+sD_s(y)$ in the angular estimate gives
$\Delta_\lambda\le D(\lambda)$. This alone yields
$1-e^{-D(\lambda)}\le c\lambda$ with $c=0.795$.
Indeed for $0<\lambda\le1/3$ the bound for $D(\lambda)/\lambda$ above gives
\begin{align*}
 \frac{D(\lambda)+\log(1-c\lambda)}{\lambda}
 &\le\frac\pi4-c+
 \frac{\lambda}{8}\big(\log(4/\lambda)-1/2-4c^2\big)
 +(0.044-c^3/3)\lambda^2\\
 &\le\frac\pi4-c+\tfrac12 e^{-3/2-4c^2}<0 .
\end{align*}
Here we discarded a negative quadratic term and maximised the remaining
expression. For $1/3\le\lambda<1/c$ use
$D'(\lambda)\le1<c/(1-c\lambda)$. For $\lambda\ge1/c$ the bound is immediate.
This gives the comparison constant used in Section~\ref{main}.
\newpage

\section{A degree saving throughout the strip}\label{power}
Let $0<k=1/\sigma-1<1$. Keep the functions of Section~\ref{analytic}
and write
\[
 \mathcal G_\lambda=\int_0^\infty F_\lambda(t)t^{-2-k}\dd t
 =\frac1{k(1+k)}\int_0^1 H_\lambda'(x)^{-k}\dd x,\qquad
 \mathcal G_0=G_0 .
\]
The second expression follows by integrating the positive parts in
the proof of Proposition~\ref{prop:blockcost}. We prove both bounds
\begin{equation}\label{saving}
 \color{ink}
 1-(\mathcal G_\lambda/G_0)^{-1/k}\le B_\sigma\lambda,\qquad
 \int_0^\infty d(m(t))\,\frac{\dd t}{t^{2+k}}\le B_\sigma k G_0 .
\end{equation}

\head{The bound independent of $\sigma$.}
Implicit differentiation gives $xa'(x)/a(x)=1/(g(x)-1)$, increasing
by Section~\ref{analytic}. Thus $a(xv)/a(x)$ is decreasing in $x$
for $0<v<1$. By the positive integral formula for $H_\lambda'$,
$\log(a/H_\lambda')$ is increasing. Differentiate in $z\in[0,1]$ the
logarithm of $\int_0^1 a^{-k(1-z)}(H_\lambda')^{-kz}\dd x$.
The derivative is $k$ times the mean of $\log(a/H_\lambda')$ under
a decreasing weight. By rearrangement it is at most $k\Delta_\lambda$.
The bounds $H_\lambda'(x)\gg_\lambda x$ and $a(x)\ll x/(1-x)$
justify differentiation. Hence
$\log(\mathcal G_\lambda/G_0)\le k\Delta_\lambda$, proving the first
bound with $3/4$ by Proposition~\ref{prop:blockcost}.

\head{A negative power mean.}
Write $\mathcal M(u)=(\int_0^1 u(x)^{-k}\dd x)^{-1/k}$ for positive
functions. For any positive mixture the mean of the mixture is at
least the same mixture of the means. Indeed, normalise the mixture
weights by the individual means and apply Jensen's inequality for
$t^{-k}$ to the functions $u/\mathcal M(u)$, then integrate in $x$.
For $0<v<1$,
\[
 \frac{\mathcal M(a(v\,\cdot))}{\mathcal M(a)}
 =\left(\frac{v\int_0^1 a^{-k}}{\int_0^v a^{-k}}\right)^{1/k}\ge h(v).
\]
In fact $a(u)^{-k}=(1-u^2)^k u^{-k}g(u)^{-k}$. The increasing
factor $g^{-k}$ reduces the proportion of the integral on $[0,v]$.
Consequently, with $s=\tanh(\lambda/2)$ and $C=\sqrt{1-s^2}$,
\[
 (\mathcal G_\lambda/G_0)^{-1/k}\ge
 \frac{2s}{\pi}\int_0^C\frac{v h(v)}{(1-v^2)\sqrt{C^2-v^2}}\dd v
 \qquad(\lambda>0).
\]
\newpage
\head{Bounding the integral by its tangent.}
For a function $b$ on $[0,1]$ let
\[
 D_b(t)=\frac1\pi\int_0^{\pi/2} t\sin u\,b(t\sin u)\dd u.
\]
The same change of order and integration by parts as in
Section~\ref{analytic} give, with $b=h$,
\[
 \frac{2s}{\pi}\int_0^C\frac{v b(v)}{(1-v^2)\sqrt{C^2-v^2}}\dd v
 =2\int_0^C\frac{D_b'(t)}{\sqrt{1-t^2}}\dd t .
\]
At $\lambda=0$ the right side is $b(1)=1$. At positive $\lambda$
its derivative is $-C D_b'(C)$. We show that $t D_h'(t)$ increases.
Put $w(v)=(1-v^2)^k v^{-k}$ and observe that
\[
 \frac{vh'(v)}{h(v)}=\frac1k
 \left(1-\frac{v w(v)}{\int_0^v w(u)\dd u}\right).
\]
The fraction inside the parentheses is the reciprocal of
$\int_0^1 w(vt)/w(v)\dd t$. The integrand increases with $v$ for
each $0<t<1$. The logarithmic derivative on the left therefore
increases from $1$ to $1/k$. In particular $h$ and
$v(vh(v))'$ increase. This proves the assertion by integration
and gives the first inequality of \eqref{saving} with $D_h'(1)$.

\head{Comparing the two constants.}
Set $b(v)=v^{1/k}$. Then $h(v)>b(v)$ for $0<v<1$ and
$h(1)=b(1)=1$. Integration by parts gives
\[
 D_b'(1)-D_h'(1)=
 \frac1\pi\int_0^1\frac{v(h(v)-b(v))}{(1-v^2)^{3/2}}\dd v>0 .
\]
Both derivatives at one are finite, so the boundary terms vanish.
Since $D_b'(1)=\beta\int_0^{\pi/2}(\sin u)^\beta\dd u/\pi$
with $\beta=1+1/k$, this proves the strict comparison claimed
after Theorem~\ref{twothm}. Indeed, retaining only $h(v)\ge v^{1/k}$
in the negative power mean argument gives the bound $D_b'(1)$,
since $tD_b'(t)$ increases. Using $\Delta_\lambda\le D(\lambda)$
in the bound independent of $\sigma$ instead gives $0.795$.
Their minimum is the elementary estimate used for comparison
in the table in Section~\ref{checks}.

\head{Degree at the saddle.}
Testing $F_\lambda(t)$ at $m(t)$ as in Proposition~\ref{prop:blockcost}
and using Fatou gives an upper bound for the last integral in
\eqref{saving} by $\liminf_{\lambda\downarrow0}
(\mathcal G_\lambda-G_0)/\lambda$. The first inequality of
\eqref{saving} bounds the latter by $k B_\sigma G_0$.
\newpage

\section{The cost of a radial monomial}\label{monoprice}
We now replace the bound on degree by one on the sum of absolute Fourier coefficients. In this section $d$ is the exponent per prime, and $H_\lambda,F_\lambda$ refer to this new constraint. Put $f(t)=\log I_0(t)$, $m=f'$ and $a=m^{-1}$, where $I_0$ is the
modified Bessel function. The derivatives $m(t)$ and $m'(t)$ are the
mean and variance of $\cos\theta$ under the density proportional to
$e^{t\cos\theta}$. Thus $m$ increases strictly from $0$ to $1$ on the
nonnegative axis. For $0\le x\le1$ put
\[
 J(x)=\sup_{t\ge0}(tx-f(t)).
\]
Then $J'=a$ on $(0,1)$, $J(0)=0$ and $J(1)=+\infty$. For $t\ge0$
write
\[
 b=m(t),\qquad d=tb,\qquad C(d)=J(b)-d\log b,
\]
with $C(0)=0$. The parameter $d$ increases from zero to infinity.
The function $C$ is increasing and concave, with $C'(d)=-\log b$.
For $0<x\le1$ a monomial gives the logarithmic gain
$C(d)+d\log x\le J(x)$, by the tangent inequality
$\log(x/b)\le x/b-1$ and convexity of $J$. The two sides agree
at $x=b$. At zero a positive power has gain $-\infty$ and the
constant monomial has gain zero.

\head{A price for the coefficient norm.}
For $0\le\lambda<1$ define
\begin{align*}
 H_\lambda(x)
 &=\sup_{d\ge0}\{(1-\lambda)C(d)+d\log x\}
   =(1-\lambda)J(x^{1/(1-\lambda)}),\\
 F_\lambda(t)&=\sup_{0\le x\le1}\{tx-H_\lambda(x)\}.
\end{align*}
The first identity follows by taking $b=x^{1/(1-\lambda)}$ with
the endpoints understood by continuity. We have $F_0=f$.
For $1/2<\sigma<1$ put $k=1/\sigma-1$ and
\[
 \mathcal G_\lambda=\int_0^\infty F_\lambda(t)t^{-2-k}\dd t,\qquad
 J_\sigma=kG_0.
\]
At $\sigma=1$ take $k=0$, $J_1=1$ and
$\Delta_\lambda=\int_0^\infty(F_\lambda(t)-f(t))t^{-2}\dd t$.
Define
\begin{equation}\label{costbound}
 A_\sigma=\frac1{J_\sigma}
 \int_0^\infty C(t m(t))\,\frac{\dd t}{t^{2+k}}
 =1-\frac1{J_\sigma}\int_0^\infty
 m(t)\log m(t)\,\frac{\dd t}{t^{1+k}}.
\end{equation}
Indeed $J(m(t))=t m(t)-f(t)$, so integration by parts applied to
$(f(t)/t)'$ gives the second form. For $0\le\lambda<1/A_\sigma$
we prove
\begin{equation}\label{pricebound}
 \color{ink}
 1-(\mathcal G_\lambda/G_0)^{-1/k}\le A_\sigma\lambda\quad(\sigma<1),
 \qquad 1-e^{-\Delta_\lambda}\le A_1\lambda\quad(\sigma=1).
\end{equation}
Each inequality has equality of first derivatives at zero.

\head{Concavity for the inverse mean.}
The function $U(\xi)=x/a(x)$ with $x=e^{-\xi}$ is increasing and
concave for $\xi>0$. To prove this, put $x=m(t)$, $u=x/t$ and
$R=tm'(t)/m(t)$, with dots denoting derivatives in $\log t$.
The Bessel equation gives $m'=1-m^2-m/t$, whence
\[
 \dot u=u(R-1),\qquad \dot R=(1+R)^2-2R/u .
\]
We have $0<R<1$. Positivity follows from the variance, and
$m(t)=t/2-t^3/16+O(t^5)$ gives $R=1-t^2/4+O(t^4)$ near zero.
At a first crossing of $1$ from below we would have $u<1/2$ and
$\dot R<0$. Since $\dot\xi=-R$, differentiating $U'=u(1-R)/R$
gives
\[
 \frac{\mathrm d}{\mathrm d\log t}U'(\xi)
 =\frac u{R^2}\left(2R/u-P(R)\right),\qquad
 P(R)=1+3R-R^2+R^3 .
\]
The bracket is $t^2/2+O(t^4)$ near zero. At its first zero
$\dot R=-R(1-R)^2$ and
\[
 \frac{\mathrm d}{\mathrm d\log t}(2R/u-P(R))
 =R(1-R)\big(P(R)+(1-R)P'(R)\big)>0 ,
\]
which is impossible. This proves concavity. Consequently $U^k$
is also concave for $0<k<1$.

\head{Integral comparison.}
By convexity $F_\lambda(t)=\int_0^1(t-H_\lambda'(x))_+\dd x$.
Substitute $x=y^{1-\lambda}$, so $H_\lambda'(x)=y^\lambda a(y)$.
For $k>0$, $r=1-k$, $M=(1+k)/r$ and $0\le\lambda<1/M$,
Tonelli's theorem gives
\[
 \mathcal G_\lambda=\frac{1-\lambda}{k(1+k)}
 \int_0^1 a(y)^{-k}y^{-(1+k)\lambda}\dd y .
\]
By the Bessel asymptotics $a(y)\sim2y$ at zero and
$a(y)\sim1/(2(1-y))$ at one. The condition at zero is precisely
$k+(1+k)\lambda<1$, or $\lambda<1/M$.
Writing $y=e^{-\xi}$ transforms it into
$\int_0^\infty e^{-(r-(1+k)\lambda)\xi}U(\xi)^k\dd\xi$.
Integration by parts yields
\[
 \mathcal G_\lambda/G_0=\frac{1-\lambda}{1-M\lambda}\E e^{(1+k)\lambda S},
\]
where $S$ has density proportional to $e^{-r\xi}(U^k)'(\xi)$
on $\xi>0$. For integers $j\ge1$,
\[
 \E S^j\le j!\,r^{1-j}\E S .
\]
Indeed $\E S^j/\E S$ is the mean of $\xi^{j-1}$ under a density
proportional to $\xi e^{-r\xi}(U^k)'(\xi)$.
Removing the decreasing factor $(U^k)'$ can only increase this mean
by the integral rearrangement inequality.

The maximiser for $F_\lambda(t)$ when $t>0$ is $x=y^{1-\lambda}$
with $t=y^\lambda a(y)$. Differentiation at this point gives
\[
 \partial_\lambda F_\lambda(t)=C(y a(y)).
\]
For $0\le\lambda\le\lambda_0<1/M$ this derivative is
$O(t^{2/(1+\lambda_0)}(1+|\log t|))$ near zero and
$O(1+\log t)$ at infinity. These follow from the asymptotics of
$a$ above and $J(y)=\int_0^y a(x)\dd x$. Thus differentiating
$\log \mathcal G_\lambda$ at zero under the integral gives
\[
 kA_\sigma=M-1+(1+k)\E S,\qquad A_\sigma\ge M+1 .
\]
Using $\log z\le z-1$ for the expectation and applying the moment bound,
\[
 \log(\mathcal G_\lambda/G_0)\le
 \sum_{j\ge1}\frac{\lambda^j}j
 \left(M^j-1+jM^{j-1}(1+k)\E S\right).
\]
By the binomial theorem
$M^j-1\le(M-1)(M+1)^{j-1}=k(M+1)^j$.
A second application to $A_\sigma=M+1+(1+k)\E S/k$
shows the bracket is at most $kA_\sigma^j$.
Summation gives $\log(\mathcal G_\lambda/G_0)\le-k\log(1-A_\sigma\lambda)$
for $\lambda<1/A_\sigma$, proving the first inequality in
\eqref{pricebound}.

\head{The limit at one.}
Since $f(t)=t+O(\log(2t))$ at infinity, $kG_0\to1$ as $k\downarrow0$,
and dominated convergence in \eqref{costbound} gives $A_\sigma\to A_1$.
For fixed $\lambda<1/A_1$ the preceding derivative bounds are uniform
for all sufficiently small $k$, so
\[
 \lim_{k\downarrow0} k^{-1}\log(\mathcal G_\lambda/G_0)
 =\lim_{k\downarrow0}(\mathcal G_\lambda-G_0)=\Delta_\lambda.
\]
This proves \eqref{pricebound} at one, with
$\Delta'_0=A_1$ by the same derivative formula.

\newpage
\tocpart{Transferring the two tails to arithmetic averages}
\section{Saddles and ranges}\label{inputs}
With $\epsilon=1$ or $-1$ define
\[
 A_X=\begin{cases}\log V,&\epsilon=1,\\
 \log\zeta(2\sigma)-\log V,&\epsilon=-1.
 \end{cases}
\]
Let $A$ be the model variable with $V$ replaced by $Z$ from
Section~\ref{change}. Write $K_A(u)=\log\E e^{uA}$. Use the saddle
and its associated scales
\[
 K_A'(r)=v,\qquad I=rv-K_A(r),\qquad
 H=r^{1/\sigma},\quad L=\log H,\quad M=H/L.
\]
The level $v$ is $\gamma+\log\tau$ on the $1$-line and $\tau$ in
the strip, increased by $\log\zeta(2\sigma)$ for the unshifted small
values $V<e^{-\tau}$ in the strip. By Sections~\ref{change}--\ref{stripcalc},
\[
 \begin{array}{c|cc}
 &\sigma=1&1/2<\sigma<1\\\hline
 r &\sim e^{\tau-1-c_0}
 &\sim\big(\sigma^2\tau\log\tau/((1-\sigma)G_0)\big)^{1/k}\\[2pt]
 I &\sim M&\sim kG_0 M/\sigma .
 \end{array}
\]
For $N=\log X$ we will prove for every fixed $B\ge1$ that
\begin{equation}\label{mainrate}
 \color{ink}
 -\log\Px(A_X>v)=I+O(M L^{-B}).
\end{equation}

\head{Individual intervals and moduli.}
Take $B_1=3/4$. In Theorems~\ref{onethm} and~\ref{twothm},
$H\ll N$ and $B_\sigma I L\le(1-\eta)N$ for some fixed $\eta>0$.
Indeed on the $1$-line, $IL\sim r$. In the strip at the endpoint
$cN^{1-\sigma}/\log N$ one has
\[
 IL/N\sim (1-\sigma)c^{1/(1-\sigma)}
              (\sigma^2/G_0)^{\sigma/(1-\sigma)} .
\]
The function $IL$ increases with the level for large $v$.

\head{Most prime moduli.}
We may restrict the additional argument to $H\gg N$ with a sufficiently
small fixed lower constant. Hereafter in this case take $N=\log Q$.
At the endpoints of Theorem~\ref{typthm}, substitution gives
$I\sim\kappa N$. Thus throughout the additional range
$N\ll H\ll N\log N$, $I\le(\kappa+o(1))N$ and
$A_\sigma I\le(\theta-\eta)N$. Such a $\theta<1$ exists since
$1/A_\sigma\le(1-k)/2<2(1-k)/(1+2k)=2(2\sigma-1)/(2-\sigma)$.
\newpage

\section{Euler products and exceptional sets}\label{cut}
Write $x_p=p^{-it}$ or $\chi(p)$ in the two arithmetic averages and
$x_p=X_p$ in the model. For a sufficiently large fixed $a$, put $Y_0=N^a$.
We need
\begin{equation}\label{short}
 \log V=\sum_{p\le Y_0}-\log|1-x_p/p^\sigma|+O(N^{-10}).
\end{equation}
In the individual case the excluded probability is $O(e^{-cN})$
for some $c>0$. This follows from \cite[Lemma 3.1]{LLR} and
\cite[Lemma 2.3]{DWZ}, completing powers at a cost $O_\sigma(Y_0^{1/2-\sigma})$.
In the second case we require an excluded probability at most
$Q^{-\kappa-c}$ for some $c>0$. We give details since the exponent matters.

\head{Exceptional characters.}
Here write $D_u=(2u-1)/(2-u)$ for $1/2<u\le1$.
We exclude a primitive character if $L(s,\chi)$ has a zero with
$\Re s\ge\sigma_0$ and $|\Im s|\le Y_0+3$, where
$1/2<\sigma_0<\sigma$. Under GRH we can fix any such $\sigma_0$.
There are then no excluded characters and we proceed directly to
the approximation below.

Unconditionally, first suppose $\kappa<D_\sigma$. Choose
$\sigma_0$ and $c>0$ so that $D_{\sigma_0}>\kappa+c$.
For each prime $Q<q\le2Q$, the fixed-modulus density estimate
\cite[Lemma 2.2]{DWZ} bounds the excluded proportion by
\[
 \ll \frac{(q(Y_0+3))^{3(1-\sigma_0)/(2-\sigma_0)}
                \log^{14}(q(Y_0+3))}{q-2}
 =Q^{-D_{\sigma_0}+o(1)}\le Q^{-\kappa-c}.
\]
Thus every modulus satisfies the required bound on the excluded proportion.

Suppose next that $\kappa\ge D_\sigma$. We claim that
$\theta>1+\kappa-2D_\sigma$. For $\sigma<3/5$ this is a hypothesis.
For $\sigma\ge3/5$, we have $k\le2/3$ and
\[
 D_\sigma(A_\sigma+1)
 \ge\frac{1-k}{1+2k}\left(\frac2{1-k}+1\right)
 =\frac{3-k}{1+2k}\ge1 .
\]
Thus $\kappa(A_\sigma-1)\ge1-2D_\sigma$ and the claim follows from
$\theta>\kappa A_\sigma$.

Choose $\sigma_0$ close enough to $\sigma$ and $c>0$ small enough
that $1+\kappa+c-2D_{\sigma_0}<\theta$. Montgomery's density estimate
\cite[Chapter 12]{Mon} bounds the number of zeros in the indicated
region, summed over primitive characters of conductor at most $2Q$, by
\[
 \ll (Q^2(Y_0+3))^{3(1-\sigma_0)/(2-\sigma_0)}\log^{14}(QY_0)
 =Q^{2-2D_{\sigma_0}+o(1)} .
\]
Each modulus with excluded proportion exceeding $Q^{-\kappa-c}$
accounts for $\gg Q^{1-\kappa-c}$ zeros. There are therefore at most
$Q^{1+\kappa+c-2D_{\sigma_0}+o(1)}=O(Q^\theta)$ such moduli.
\head{Approximating the logarithm.}
For every remaining character the branch of $\log L$ from the right
is $O_{\sigma,\sigma_0}(N)$ for $\Re s\ge(\sigma+\sigma_0)/2$,
$|\Im s|\le Y_0$. Use Borel--Carath\'eodory on discs centred on the
line $\Re s=2$ reaching $\sigma_0$, and polynomial growth.
Apply truncated Perron to $\log L(\sigma+z,\chi)$ with initial
abscissa $1-\sigma+1/\log Y_0$, height $Y_0$ and cutoff
$\lfloor Y_0\rfloor+1/2$. Shift to $\Re z=-(\sigma-\sigma_0)/2$.
Apart from the residue the error is
\[
 \ll NY_0^{-(\sigma-\sigma_0)/2}\log Y_0+
 NY_0^{-\sigma}+Y_0^{-\sigma}\log^2Y_0 .
\]
The last term follows by summing the Perron error harmonically near
the cutoff and using absolute convergence away from it.
Completing powers as above proves \eqref{short} for sufficiently large $a$.
The excluded probabilities in both cases are $O(e^{-I-c'N})$
for some $c'>0$.
\newpage

\section{Two estimates for Fourier polynomials}\label{arithmetic}
A Fourier monomial $\prod x_p^{j_p}$ corresponds to the reduced fraction
$\prod p^{j_p}$. For a finite Fourier polynomial $P$ let $\|P\|_1$
denote the sum of its absolute coefficients. Put $\Ex$ for either
arithmetic mean and $\E$ for the independent mean.

\head{Individual averages.}
If both numerator and denominator are $\le e^l<X$, then
\begin{equation}\label{avg}
 |\Ex P-\E P|\ll e^{l-N}\|P\|_1 .
\end{equation}
A nonconstant monomial has mean $-1/(q-2)$ for the characters.
For heights use that the absolute logarithm of its fraction is
$\ge e^{-l}$ and integrate. In particular a polynomial in a prime
sum and its conjugate, of degree $\le j$ in each separately, uses
$l=j\log y$ if the primes are at most $y$.

\head{Averaging over the modulus.}
When $N=\log Q$ we only require $l\le N^{O(1)}$ and use primes below
$Q$. The difference between a distinct numerator and denominator has
$O(1+l/N)$ prime divisors above $Q$. Hence
\[
 \sum_{\substack{Q<q\le2Q\\q\ {\rm prime}}}|\mathbb E_q P-\E P|
 \ll (1+l/N)\|P\|_1 .
\]
For fixed $\eta>0$, any list of $\exp(o(N))$ polynomials independent of
$q$ satisfying $\log\|P\|_1\le(\theta-\eta)N$ therefore obeys
\begin{equation}\label{avgq}
 |\mathbb E_qP-\E P|\le e^{-\eta N/3}
\end{equation}
simultaneously outside $O(Q^\theta)$ primes, by Markov's inequality.
We may decrease $\eta$ by fixed factors in applying this statement.

\head{Uniformity in the threshold.}
Use a grid of mesh $N^{-5}$ in $v$ for the extra range of
Theorem~\ref{typthm}, including adjacent grid points on both sides
and both signs. The list has polynomial size. The grid may cover the
union of the intervals for $Q<q\le2Q$ since the estimates of
Section~\ref{inputs} have fixed slack. In this range $r\ll (N\log N)^\sigma$,
so moving one step changes $I$ by $o(1)$, by $I'(v)=r$ for the chosen law.
Moreover $r$ changes by a factor $1+o(1)$ by \eqref{var}.
After estimating all the grid probabilities on the same set of primes,
monotonicity gives \eqref{mainrate} throughout. Uniting the finitely
many exceptional sets for the signs and translations preserves the bound.
\newpage

\section{Choosing the prime intervals}\label{blocks}
Take $\delta=L^{-B}$, and fix a sufficiently large constant $D$
depending on $B,\sigma$. For definiteness take
\[
 D(2\sigma-1)>20(B+5),\quad
 D(1-\sigma)>20(B+5)\quad\text{if }\sigma<1 ,
\]
where the first condition is also imposed at $\sigma=1$.
In Theorem~\ref{typthm} also require
$D(2\sigma/(1+1/A_\sigma)-1)>20(B+5)$, possible by
$1/A_\sigma\le(1-k)/2<2\sigma-1$.
Call primes below or equal to $HL^{-D}$ small, and
$HL^{-D}<p\le HL^D$ the middle range.

\head{Discarding the long sum for individual averages.}
For $H\ll N$ the linear sum above $y=HL^D$ in \eqref{short}
is $O(\delta M/r)$ outside probability $\le e^{-M\sqrt{\log L}}$.
Here $H$ can tend to infinity arbitrarily slowly.
Split $y<p\le Y_0$ into consecutive intervals $P<p\le2P$, truncating
the last interval. Choose a sufficiently small constant $c>0$ and put
\[
 j=\left\lceil cH/\log(2P)\right\rceil,\qquad
 b_P=\frac{\delta M}{r}(P/y)^{-(2\sigma-1)/4}.
\]
By \eqref{avg} the $2j$th moment of the modulus of each sum is at most
\[
 j!\left(\sum_{P<p\le2P}p^{-2\sigma}\right)^j+
 O\big(e^{-N+3j\log(2P)}\big).
\]
For the diagonal match the two lists of primes. After division by
$b_P^{2j}$ the second term remains $O(e^{-N/2})$ since
$\log^+(1/b_P)\ll\log(2P)$ and $\log(2P)\ll\log N$.
The first is bounded by
\[
 \left(C L^{2B-D(2\sigma-1)}
             (P/y)^{-(2\sigma-1)/2}\right)^j .
\]
If $P\le y^2$, then $j\gg M$ and summing costs $O(L)$ terms.
If $P>y^2$, the bound is $\ll e^{-c' H}P^{-c'}$ for some $c'>0$
since $j\log P\gg H$. The thresholds sum to $O(\delta M/r)$.
This proves the claim. Higher harmonics above $HL^{-D}$ cost
$O((HL^{-D})^{1-2\sigma})=o(\delta M/r)$ pointwise.
\newpage

\head{The block variables.}
Use the middle range in both cases. For the upper probability bound
of Theorem~\ref{typthm} also take the range $HL^D<p\le Y_0$.
Divide each range into intervals with equally spaced logarithmic
endpoints and relative width $\asymp L^{-D}$. Denote the left endpoint
by $P$ and the prime count by $n$, both varying with the interval.
The prime number theorem with classical remainder gives
$n\gg H L^{-2D-1}$. There are $O(L^{D+1})$ intervals since
$\log Y_0\ll L$ in the additional range. Use
\[
 Z_P=\frac{\epsilon}{n}\sum_{p\text{ in interval}}x_p
 \quad\text{in the middle},\qquad
 Z_P=\frac{\epsilon}{n}\sum_{p\text{ in interval}}(P/p)^\sigma x_p
 \quad\text{above it}.
\]
Thus $|Z_P|\le1$. The latter definition retains the exact coefficients
for the long sum. The error from the middle mesh is
\[
 \ll L^{-D}\sum_{HL^{-D}<p\le HL^D}p^{-\sigma}
 =o(\delta M/r).
\]
Let $A_0$ be the maximum contribution from the small Euler factors,
including the entire additive constant when $\epsilon=-1$.
Off the exceptional sets just estimated the event $A_X>v$ implies
\begin{equation}\label{event}
 A_0+\sum_P n |Z_P|/P^\sigma\ge v-O(\delta M/r).
\end{equation}

\head{The central model.}
In sums marked by a prime we keep only the middle intervals. Set
\[
 K_0(u)=uA_0+\sum_P' n f(u/P^\sigma).
\]
Uniformly on compact positive ranges of $u/r$,
\begin{equation}\label{core}
 |K_A(u)-K_0(u)|+u|K_A'(u)-K_0'(u)|=o(M\delta).
\end{equation}
For the small primes the local maximum estimates of Section~\ref{change}
give a cost $O(L)$ per prime. Above $HL^D$ use centring and the bound
$O(r^2\sum_{p>HL^D}p^{-2\sigma})$ for the two costs together.
In the middle the higher harmonics contribute $O(p^{-2\sigma})$
pointwise, giving an error in the tilted mean of
$O(p^{-2\sigma}+rp^{-3\sigma})$ by comparing the two tilted densities.
After multiplication by $u$ and summation this is a power saving
relative to $M$. Finally $f'+tf''$ is bounded, so the mesh costs at most
a constant times $r$ times the preceding mesh error.
\newpage

\section{The cost of changing the saddle}\label{changeprice}
Use the functions $H_\lambda,F_\lambda$ of Section~\ref{analytic}
in the individual case and of Section~\ref{monoprice} in the other.
Write $b=B_\sigma$ or $A_\sigma$, respectively.
Choose $\nu>b$ so close to $b$ that
\[
 \nu IL<(1-\eta)N\quad\text{or}\quad
 \nu I<(\theta-\eta)N
\]
in the respective case, reducing $\eta$ as necessary. For $0\le\lambda\le1/\nu$
choose $u=zr$ with
\[
 z=e^{-\Delta_\lambda}\quad(\sigma=1),\qquad
 z=(\mathcal G_\lambda/G_0)^{-1/k}\quad(\sigma<1).
\]
In the monomial case the integral in Section~\ref{monoprice} for
$\sigma<1$ converges uniformly over these prices, since
\[
 \lambda\le1/\nu<1/A_\sigma\le(1-k)/2<(1-k)/(1+k).
\]
In both constructions $1-z\le b\lambda$, hence $z\ge1-b/\nu>0$.
We claim
\begin{equation}\label{tangent}
 u(v-A_0)-\sum_P n F_\lambda(u/P^\sigma)
 \ \ge\ I-I(1-z)-o(\lambda M)-O(\delta M).
\end{equation}

\head{The excess transform.}
On the middle intervals $F_\lambda-f$ is nonnegative and
$2$-Lipschitz, so the mesh costs $o(M\delta)$. Partial summation
against the prime number theorem gives an error
$O(H L^{O(D)}e^{-c\sqrt L})$. In the integral replace $\log p$
by $L(1+O_D(\log L/L))$ and substitute $t=u/p^\sigma$.
Extending the nonnegative integral gives the bound
\[
 \sum_P' n(F_\lambda-f)(u/P^\sigma)
 \le (1+o(1))\frac{u^{1/\sigma}}{\sigma L}
 \begin{cases}
   \Delta_\lambda,&\sigma=1,\\
   \mathcal G_\lambda-G_0,&\sigma<1
 \end{cases}
 +o(M\delta).
\]
The relative error multiplies a difference of size $O(\lambda)$,
uniformly down to zero. Indeed $\Delta_\lambda=-\log z$ on the
$1$-line and $\mathcal G_\lambda-G_0=G_0(z^{-k}-1)$ in the strip,
where $z\ge1-b/\nu$ and $1-z\le b\lambda$. Above the middle range, when used,
$F_\lambda(t)\ll t^{2/(1+1/A_\sigma)}$ for $0<t\le1$.
Indeed $J(x)\ge x^2$ by $I_0(t)\le e^{t^2/4}$ and one can maximise
$tx-(1-\lambda)x^{2/(1-\lambda)}$ explicitly. The choice of $D$
makes the sum over these additional intervals $o(M\delta)$.
\newpage

\head{The $1$-line.}
For $w\asymp r$,
\[
 K_0''(w)=\sum_P' n f''(w/P)/P^2\sim\frac1{wL}.
\]
Over compact subintervals of $0<t=w/p<\infty$ this follows by the
prime number theorem after the substitution. The tails are uniformly
negligible by $f''(t)\ll\min(1,t^{-2})$ and the integral of $f''$ is $1$.
By \eqref{core},
\begin{align*}
 K_0(u)-K_0(r)+(r-u)v
 &=\int_u^r (w-u)K_0''(w)\dd w+o(M\delta)\\
 &=(1+o(1))M(1-z+z\log z)+o(M\delta).
\end{align*}
Adding $M z\Delta_\lambda$ leaves $M(1-z)$, proving
\eqref{tangent} since $M\sim I$.

\head{The strip.}
Put $\alpha=1/\sigma=1+k$. By \eqref{Kstrip}, \eqref{core} and
Section~\ref{change}, $K_0(wr)/M\to G_0 w^\alpha/\sigma$ locally
uniformly for $w>0$. The derivatives converge locally uniformly as
well, by bounding them between the two difference quotients of
convex functions. Integrating on $[z,1]$ therefore yields
\[
 K_0(u)-K_0(r)+(r-u)v
 =\frac{G_0 M}{\sigma}
 (z^\alpha-1+\alpha(1-z))+o(\lambda M).
\]
Adding $M z^\alpha(\mathcal G_\lambda-G_0)/\sigma$ to the main term,
use $z^\alpha\mathcal G_\lambda=zG_0$. The total is
$kG_0M(1-z)/\sigma$, proving \eqref{tangent}.

\head{Cost at the original saddle.}
Let $b_P=m(r/P^\sigma)$ on the middle intervals. We shall also use
\begin{equation}\label{costlower}
 \sum_P' n\,d(b_P)\le (B_\sigma+o(1))I,\qquad
 \sum_P' n\,C(b_Pa(b_P))\le (A_\sigma+o(1))I .
\end{equation}
Here $d$ is from Section~\ref{analytic}, and $C$ from Section~\ref{monoprice}.
The two functions of $t=r/P^\sigma$ are increasing and bounded on the
middle range by powers of $L$. Replace $r$ by $(1+O(L^{-D}))r$ to
majorise at the individual primes. Partial summation and the same
substitution bound each sum by $(1+o(1))M/\sigma$ times the integral
against $t^{-2-k}\dd t$. Apply Proposition~\ref{prop:blockcost},
\eqref{saving} and \eqref{costbound}. The bounds remain true with
$r$ replaced by $(1+O(\delta))r$.
\newpage

\section{Nonnegative polynomials on one interval}\label{tests}
Write $x=|Z_P|$. Fix a cap $b_*=1-L^{-4D}$ and a mesh $h=L^{-40D}$.
We construct a test $R(x^2)$ with gain $U(x)$ per prime and cost $c$
per prime. The zero-cost choice is $R=1$, $U=0$. In both cases
\begin{equation}\label{mean}
 \E R(x^2)\le\exp(O(nL^{-30D})).
\end{equation}
For either block variable rotation invariance and the bound on its
coefficients give $\E e^{tn\Re Z_P}\le e^{nf(t)}$.
By a mesh of angles of width $h$ and Chernoff's inequality this yields
\[
 \PP(x\ge w)\ll h^{-1}\exp(-nJ((w-h)_+)).
\]

\head{Degree as cost.}
Take $c=d\in[0,d(b_*)]$ and $U=U_d$ as in Section~\ref{analytic}.
For $l=\lfloor nh\rfloor$ take the product over
$1\le j\le\lfloor d/h\rfloor$ of
$1+T_l(x/b(jh))^2$, where $T_l$ is the Chebyshev polynomial.
This is a polynomial in $x^2$ of degree at most $nd$, and
\[
 \log R(x^2)=nU_d(x)+O(nL^{-35D}),\qquad
 \log\|R(|Z_P|^2)\|_1\ll nd\log L .
\]
Indeed the logarithm of a factor is
$2l\operatorname{arcosh}_+(x/b(jh))+O(1)$.
The integrand is decreasing and $b(z)\asymp\sqrt z$ near zero,
so the right-sum error is $O(h\log(1/h))$ before multiplying by $n$.
The number of factors is polynomial in $L$ and rounding errors are
absorbed. The coefficient bound follows from the Chebyshev recurrence
and $b(h)\gg\sqrt h$, since $\|Z_P\|_1\le1$.
The Lipschitz constant of $U_d$ is at most $a(b_*)\ll L^{4D}$.
Bin $x$ with width $h$, using the lower endpoint minus $h$ in
the probability bound and $U_d\le J$ there. This proves \eqref{mean}.

\head{Coefficient sum as cost.}
Use $d\in[0,b_*a(b_*)]$, $c=C(d)$ and $U(x)=C(d)+d\log x$.
Round $nd$ down to an even integer $nd'$ and take
$R(x^2)=e^{nC(d')}x^{nd'}$. Its log coefficient norm is at most
$nC(d')\le nc$. Since $C$ is concave and $C(y)\ll y\log(2/y)$
near zero, $\log R\ge nU(x)-O(\log n)$.
\newpage
To verify \eqref{mean}, let $b'a(b')=d'$ and take $d'>0$.
The tangent at $b'$ bounds $C(d')+d'\log x$ above by
$J(b')+a(b')(x-b')$, with slope $O(L^{4D})$. Use this line in the
same bins. Convexity bounds it by $J$, with the stronger saving
$(x-b')^2/2$ since $J''\ge1$. This proves \eqref{mean} for the
monomial too. For later use, if $d=b a(b)$, then
$|b'-b|\ll n^{-1/2}$ since $(x a(x))'\ge x$. The tangent estimate
thus holds with $b$ in place of $b'$ up to $O(L^{O(D)}/\sqrt n)$
in the exponent per prime. Indeed $a'(x)=a(x)/(x(g(x)-1))$
is polynomially bounded up to $b_*$ by $g(x)\ge2/(1+x^2)$.

\head{The cap in the optimisation.}
For $t=u/P^\sigma\le L^D$ and $0\le\lambda\le1/\nu$, in both cases
\begin{equation}\label{cap}
 \max_{\text{allowed costs }c}\{U(x)-\lambda c\}
 \ \ge\ tx-F_\lambda(t).
\end{equation}
When the unrestricted maximum occurs below the cap this follows
from the definition of the conjugate. In the degree case the cap
can intervene only if $x/\cosh(\lambda/2)\ge b_*$, hence
$\lambda=O(L^{-2D})$ and $\lambda d(b_*)=O(1)$.
At the cap the value is at least $J(b_*)-O(1)$ by monotonicity.
In the monomial case the cap intervenes when $x\ge b_*^{1-\lambda}$,
so its value is at least $(1-\lambda)J(b_*)$.
Here $1-\lambda>1/2$ by $A_\sigma\ge2$.
Testing $J$ at $L^{4D}$ gives $J(b_*)\ge 2D\log L-O(1)$, whereas
\[
 tx-F_\lambda(t)\le t-f(t)\le (D/2)\log L+O(1).
\]
This proves \eqref{cap} including the endpoints of the radius interval.

\head{Rounding.}
For the degree construction every gain is realised up to the stated
error by one of $O(1+d(b_*)/h)$ tests. For monomials there are at most
$1+nb_*a(b_*)$ tests. For the upper bound take only products from vectors with
$\sum_P n c_P\le\nu I$. Round each such vector down block by block.
The degree becomes at most $\lfloor nh\rfloor\lfloor d/h\rfloor\le nd$
in the first construction, and $C(d')\le C(d)$ in the second. The full
Cartesian product bounds the size of the retained list by
$\exp(L^{O(D)})=\exp(o(M\delta))$. This includes the threshold grid
of Section~\ref{arithmetic} for Theorem~\ref{typthm}, where $\log N\ll L$.
In that case $N=\log Q$, and at each grid point both the intervals
and the retained list are independent of $q$.
\newpage

\section{The upper probability bound}\label{up}
Fix the vector $x_P=|Z_P|$ and impose the single constraint
$\sum_P n c_P\le\nu I$. For the choices of Section~\ref{tests}
the largest value of $\sum_P n U(x_P)$ is
\[
 \inf_{\lambda\ge0}
 \left\{\nu I\lambda+\sum_P n\max_{c_P}
              (U(x_P)-\lambda c_P)\right\}.
\]
The equality follows from concavity in the cost. In the degree case
the optimising degree is $d(\min(b_*,x_P/\cosh(\lambda/2)))$.
In the monomial case $C^{-1}$ is convex and $\log x_P\le0$,
so the gain is concave as a function of $c_P$. For $\lambda<1$
the maximiser uses $\min(b_*,x_P^{1/(1-\lambda)})$ as its radius.
At $x_P=0$ take zero cost. For monomials with $\lambda>1$ take zero
cost on every block. At $\lambda=1$ only the blocks with $x_P=1$
can use a positive cost, and on them every allowed cost is optimal.
Thus the total cost decreases continuously to zero, with any jump at
$\lambda=1$ filled by the indicated choices. If the constraint binds
we can meet it with equality. Otherwise take $\lambda=0$.

For $\lambda\ge1/\nu$ the first term already suffices. For the remaining
prices, \eqref{event}, \eqref{cap} and \eqref{tangent} give a lower bound
\[
 I+(\nu-b)\lambda I-o(\lambda M)-O(M\delta)\ \ge\ I-O(M\delta)
\]
on the event under consideration, outside the discarded sets.
After rounding, at least one retained product is
$\ge\exp(I-O(M\delta))$ on this event.

\head{The model means.}
We need only an upper bound for the expectation of each retained
product. By independence its mean factors over the intervals.
For the middle intervals, \eqref{mean} gives
\[
 \sum_P'\log^+\E R_P
 \ll L^{-30D}\sum_P'n\le HL^{-29D}=o(M\delta),
\]
since their primes are at most $HL^D$. Here $\log^+x=\max(0,\log x)$.

For $P\ge HL^D$ use the exact weights
$w_p=(P/p)^\sigma\le1$ in $x=|Z_P|$.
Write $b=m(t)$ and $d'=tb$ for the rounded exponent, so $nd'$ is
even and $t\le a(b_*)\ll L^{4D}$. For $d'>0$ the tangent inequality
$\log(x/b)\le x/b-1$ gives
\[
 R_P=e^{nC(d')}x^{nd'}\le e^{ntx-nf(t)}.
\]
Integrating over $|\phi|\le(1+s)^{-1/2}$ in the angular formula for
$I_0(s)$ gives $e^s\le C_*\sqrt{1+s}\,I_0(s)$ for $s\ge0$.
By rotation invariance and independence,
$\E I_0(ntx)=\prod_p I_0(tw_p)$. Since $x\le1$ and $f$ is increasing,
\[
 \E R_P\le C_*\sqrt{1+nt}\,
 \exp\left(\sum_p\{f(tw_p)-f(t)\}\right)\le C_*\sqrt{1+nt}.
\]
For $d'=0$ the mean is one. As $\log n\ll L$ and there are
$O(L^{D+1})$ such intervals, we obtain
\[
 \sum_{P\ge HL^D}\log^+\E R_P\ll L^{D+2}=o(M\delta).
\]
The product mean is therefore at most $\exp(o(M\delta))$ uniformly
over the retained list.
\head{Transfer.}
For individual averages the two log lengths are at most
$\nu I(L+D\log L)<(1-\eta/2)N$ and the log coefficient sum is
$O(M\log L)=o(N)$. For the averaged moduli the log coefficient sum
is at most $\nu I$, and log lengths are at most $Y_0 L^{O(D)}$.
Thus \eqref{avg} or \eqref{avgq} transfers the means with exponentially
small additive errors. Markov's inequality at the level
$\exp(I-O(M\delta))$, followed by summation over the retained list
and addition of the discarded probabilities, gives
$\Px(A_X>v)\le\exp(-I+O(M\delta))$.
\newpage

\section{Localising the lower bound}\label{low}
Use only middle blocks and take $r'=r(1+C_1\delta)$ with a sufficiently
large fixed $C_1$. By \eqref{var} and \eqref{core},
\[
 K_0'(r')\ge v+c_\sigma C_1\delta M/r,\qquad
 r'K_0'(r')-K_0(r')=I+O(M\delta).
\]
For $b=m(r'/P^\sigma)$, below the cap, use the radial polynomial of
Section~\ref{tests} at degree $d(b)$ or exponent $ba(b)$ respectively.
Let $\rho=L^{-3D}$ and set
\[
 W_P=R(|Z_P|^2)(1+\Re Z_P)^{\lfloor n\rho^3\rfloor}.
\]
For each block one has in the independent model
\begin{align}
 \log \E W_P&=n\rho^3\log(1+b)+O(n\rho^6),\label{weight}\\
 \E\!\left[W_P\big((|Z_P|-b)^2+(\Re Z_P-b)^2\big)\right]&\ll\rho^2\E W_P .
 \label{concentration}
\end{align}

\head{Upper estimates.}
Write $x=|Z_P|$. For $x\le b$ the radial gain per prime is at most
$J(x)$ up to the errors of Section~\ref{tests}. For $x>b$ there is a
saving of $(x-b)^2/2$ by Proposition~\ref{prop:blockcost} or the
monomial tangent estimate. The directional factor contributes at most
$\rho^3\log(1+b)+\rho^3(x-b)_++O(1/n)$ per prime. This gives the upper
estimate in \eqref{weight} by the same bins. More explicitly, the
Chebyshev gain or the tangent majorant for the monomial can be
evaluated at the lower bin endpoint minus $h$, truncated at zero,
with an error $O(L^{4D}h+L^{O(D)}/\sqrt n)=o(\rho^6)$.
On $x>b+\rho$ the loss is $\gg\rho^2$ per prime. On
$\Re Z_P<b-\rho$ bound the directional factor by
$(1+b-\rho)^{\lfloor n\rho^3\rfloor}$ to obtain a loss $\gg\rho^4$.

\head{Matching lower estimate.}
Under the tilt $\exp(n(t\Re Z_P-f(t)))$ with $t=r'/P^\sigma$,
the mean is $b$ and the mean square deviation is at most $1/n$.
Thus $|Z_P-b|\le h$ has tilted probability $1-o(1)$.
On this ball the radial log weight is at least
$nJ(b)-o(n\rho^6)$ by the approximation of Section~\ref{tests}.
For the monomial use $b\gg L^{-D}$ and the slope $ba(b)/x\ll L^D$
there. Since $J(b)=tb-f(t)$, undoing the tilt gives the matching lower
bound in \eqref{weight}. The losses $n\rho^2$ and $n\rho^4$ both dominate
$n\rho^6+\log(1/\rho)$, since $n\gg H L^{-2D-1}$. On the remaining
set $b-\rho\le\Re Z_P\le |Z_P|\le b+\rho$.
This proves \eqref{concentration}.
\newpage

\section{Removing the weight and finishing the proof}\label{endproof}
Write $j=\lceil L^{B+6}\rceil$ and set
\[
 W=W_0\prod_P'W_P,\qquad
 W_0=\prod_{p\le HL^{-D}}\left(\frac{1+\epsilon\Re x_p}2\right)^j.
\]
Each small factor has mean $4^{-j}\binom{2j}j\asymp j^{-1/2}$.
Consequently $\log\E W=o(M\delta)$ by \eqref{weight}.
The extra log lengths from $W_0$ and the directional factors are
$O(jHL^{-D}+\rho^3HL^D)=o(H)$. Their combined log coefficient
sum is $o(M)$. By \eqref{costlower}, the transfer of $W$ and of
$W$ times any one of the polynomials below still has a fixed margin
in \eqref{avg} or \eqref{avgq}. Each multiplier has polynomially
bounded coefficient sum in $N$ and adds $O(\log N)$ to the log lengths.

\head{Three deviations.}
With probability weighted by $W$ in the model, the mean of
$1-\epsilon\Re x_p$ at a small prime is $1/(j+1)$ by the ratio
of successive binomial integrals. The small-prime deficit below
$A_0$ is bounded by a constant times the polynomial
\[
 \sum_{p\le HL^{-D}}(1-\epsilon\Re x_p)/p^\sigma .
\]
Its weighted mean is $o(\delta M/r)$ by summing $p^{-\sigma}$,
using $\sum_{p\le H}1/p\ll\log L$ on the $1$-line.
For each middle block take
$(|Z_P|^2-b^2)^2+(\Re Z_P-b)^2$, with weighted mean
$O(\rho^2)$ by \eqref{concentration}.
For Theorem~\ref{typthm} also take
$|\sum_{HL^D<p\le Y_0} x_p/p^\sigma|^2$. By independence its weighted
mean is $O((HL^D)^{1-2\sigma})=o((\delta M/r)^2)$.
For the individual estimates use the discarded set of Section~\ref{blocks}
after removing the weight.

\head{The arithmetic event.}
Since $\log\E W=o(M\delta)$ and $M=O(N)$, the exponential transfer
errors are negligible after division by $\E W$, even after
multiplication by any fixed power of $N$. Transfer the means and
apply Markov's inequality. At least half the
arithmetic weight has the small deficit and, where used, the large
sum in modulus $\ll\delta M/r$, and simultaneously
\[
 |\Re Z_P-b|\le L^{-2D},\qquad \big||Z_P|^2-b^2\big|\le L^{-2D}
\]
on every middle block. The union bound costs $O(L^{D+1}L^{4D}\rho^2)=o(1)$.
Here and below the constants in the deficit bounds can be fixed
independently of $C_1$ for all sufficiently large $H$.
\newpage

On this set the middle sum differs from $\sum_P' nb/P^\sigma$ by
$o(\delta M/r)$. In particular the retained expression exceeds $v$
with room for the errors in Sections~\ref{cut} and~\ref{blocks} if
$C_1$ is sufficiently large. Moreover $|Z_P|\le b+L^{-D}$.
For the degree test use that the slope of $U_{d(b)}$ is at most
$a(b)$, and for the monomial use its tangent. Thus
\begin{align*}
 \log W&\le\sum_P' nJ(b)+
 O\left(L^{-D}\sum_P' n r'/P^\sigma\right)+o(M\delta)\\
 &= r'K_0'(r')-K_0(r')+O(M\delta)=I+O(M\delta).
\end{align*}
The directional factors cost at most $O(\rho^3\sum_P' n)=o(M\delta)$.
Removing the weight now gives ordinary probability at least
$\exp(-I-O(M\delta))$. Only at this stage subtract the excluded
probabilities. They are negligible by Sections~\ref{cut} and~\ref{blocks}.
This proves the lower probability bound, and hence \eqref{mainrate}.

\head{Returning to the original variables.}
The rate of the reflected model at $v$ differs from $I(v)$ of
Section~\ref{change} by $-2v+\log\zeta(2\sigma)$, smaller than every
fixed-order remainder. The additional translation for $V<e^{-\tau}$
in the strip is also negligible by Section~\ref{stripcalc}.
Finally $L\sim\tau$ on the $1$-line, and
$L\sim(\log\tau)/(1-\sigma)$ in the strip. Taking $B$ sufficiently
large for the prescribed order and using Sections~\ref{onecalc}
and~\ref{stripcalc} proves Theorems~\ref{onethm}--\ref{typthm}.

\head{Where the two scales separate.}
For individual averages, \eqref{avg} requires log lengths below
$\log X$ with slack. The degree bound gives this when $IL$ is
a sufficiently small multiple of $\log X$. In \eqref{avgq} it is
the logarithm of the coefficient sum that must be bounded. The
monomial construction makes this comparable to $I$ itself.
RH or GRH controls the Euler approximation in Section~\ref{cut}.
It supplies no such change to the length estimate used in this proof.
\newpage

\section{Relative estimates by small translations}\label{cloudintro}
For the proof of Theorem~\ref{ratioThm} write
\[
 N=\log X,\quad \ell=\log N,\quad n=N/\ell,\quad
 Z_0=\epsilon Y,\quad \mathcal K(r)=\log\E e^{rZ_0},\quad
 v=\mathcal K'(r),\qquad \epsilon=\pm1 .
\]
For $r\le b_\sigma N^\sigma$ with $b_\sigma>0$ sufficiently small,
we prove that as $v\to\infty$,
\begin{equation}\label{relative}
 \color{ink}
 \Px(\epsilon\log V>v)\sim\PP(Z_0>v)
 \sim\frac{\exp(\mathcal K(r)-rv)}{r\sqrt{2\pi\mathcal K''(r)}} .
\end{equation}
For the lower tail in Theorem~\ref{ratioThm}, replace $v$ by
$v-\log\zeta(2\sigma)$ and take $\epsilon=-1$. Section~\ref{change}
then gives the saddle $r-2$ in terms of the upper saddle $r$.
Sections~\ref{onecalc} and~\ref{stripcalc} give the ranges in $\tau$.
\subsection{Finite prime sums and ordinary averages}\label{cloudfinite}
Fix $M>1000$ arbitrarily. We choose $b_\sigma$ independently of $M$.
Let $\Ex$ average over \emph{all} characters or over $[T,2T]$, with
$e^{i\theta_p}=\chi(p)$ or $p^{-it}$, respectively.
Put $y=N^B$, $B=200/(2\sigma-1)$, and define
\[
 h_p(\theta)=\epsilon\sum_{m\ge1}\frac{\cos(m\theta)}{mp^{m\sigma}}.
\]
Fix a small constant $a>0$. Keep all harmonics for $p\le aN$, and only
$p^m\le y$ for $p>aN$. In what follows $h_p$ denotes the resulting
function. Put
\[
 S_0=\sum_{p\le aN}h_p(\theta_p),\quad L=\sum_{aN<p\le y}h_p(\theta_p),
 \quad S=S_0+L,\quad M_0=\E e^{r S_0},\quad M_1=\E e^{rL}.
\]
Both factors are at least one. Uniformly outside an exceptional set of
probability $O_\sigma(X^{-\delta})$ for some fixed $\delta>0$,
including the principal character and any zeros,
\begin{equation}\label{cloudcut}
 \epsilon\log V=S+O_\sigma(N^{-30}).
\end{equation}
Indeed \cite[Lemma 3.1]{LLR} and \cite[Lemma 2.3]{DWZ} give errors
$O_\sigma(N^{-47})$ and $O_\sigma(N^{-49}\ell^2)$, respectively.
Completing powers at small primes costs $O_\sigma(y^{1/2-\sigma})$
by splitting at $\sqrt y$.
For $z=r+i u$, $|u|\le Mr$, $r\le N^\sigma$, independence gives
\begin{equation}\label{cloudmodel}
 \frac{\E e^{zS}}{M_0M_1}
   =\frac{\E e^{zZ_0}}{e^{\mathcal K(r)}}+O_M(N^{-30}),\qquad
 \log(M_0M_1)=\mathcal K(r)+O(N^{-30}).
\end{equation}
Indeed the contribution of the independent primes past $y$ is
$1+O_\sigma(|z|^2y^{1-2\sigma})$ by centring, and the omitted powers
give a pointwise perturbation $O_\sigma(|z|y^{1/2-\sigma})$
in the exponent.

Use the coefficient norm of Section~\ref{arithmetic} and call the
largest numerator or denominator the length. For length at most $X^{1/5}$,
\begin{equation}\label{cloudorth}
 |\Ex P-\E P|\ll X^{-4/5}\|P\|_1 .
\end{equation}
For heights this is \eqref{avg}. The average over all characters
equals the model mean by orthogonality. All frequency estimates are
uniform on the stated ranges for fixed $M$.

\subsection{A positive upper polynomial at the small primes}\label{cloudenv}
Fix $D\ge1000$. We may take $a=a(\sigma,D)>0$ so small that the
following construction works for every $0<r\le N^\sigma$.
For $|u|\le Dr$, $z=r+iu$, put $B_z=e^{z S_0}/M_0$.
There are polynomials $P_z,Q,Q'$ of length $\le X^{1/100}$
and coefficient norm $\le e^n$ satisfying pointwise
\begin{align}
 0\le B_r\le Q\le Q',\qquad
 |B_z-P_z|\le Q'-Q,\qquad
 \E Q,\ \E Q'=1+O(N^{-35}).\label{cloudmaj}
\end{align}
In particular $\|B_r\|_\infty\le e^n$.

For a single prime, put $w=(1+r p^{-\sigma})^{-1/2}$.
The $j$th coefficient of $e^{z h_p}/\E e^{r h_p}$ has modulus
$\le C_{\sigma,D}\exp(-c_\sigma w|j|)$.
Indeed shift the contour by $-i v$ for $v=c_\sigma w\operatorname{sgn} j$.
The cosine series and its first two derivatives are
$O_\sigma(p^{-\sigma})$ on a fixed strip. The real part of the
shifted exponent is bounded above by
\[
 r h_p(\theta+uv/r)+O_{\sigma,D}(r p^{-\sigma}v^2).
\]
The real translation does not change the normalising integral.

Divide $p\le aN$ into blocks $P/2<p\le P$, $P=aN2^{-j}$, $j\ge0$,
omitting empty blocks. Write $m_P$ for the prime count and
$W_P=1+(N/P)^{\sigma/2}$. On one block the coefficient norm of
the normalised product, with each term multiplied by
$\exp(c_\sigma'\sum |j_p|/W_P)$, is at most
$(C_{\sigma,D}'W_P)^{m_P}$ by geometric summation.
Truncating at total degree
\[
 k_P=\left\lceil C_{\sigma,D}''
 W_P\{m_P\log(C_{\sigma,D}'W_P)+50\ell\}\right\rceil
\]
therefore gives uniform error at most $\Delta=N^{-40}$.
Denote the block truncation by $P_{z,P}$. Take
\[
 P_z=\prod_P P_{z,P},\qquad Q=\prod_P(P_{r,P}+\Delta),
 \qquad Q'=\prod_P(P_{r,P}+2\Delta).
\]
Let $b_P$ be the positive normalised block at $r$. This is also the
modulus of the exact block at $z$, and $q_P=P_{r,P}+\Delta\ge b_P$.
Expanding the product in the truncation errors gives
\[
 |B_z-P_z|\le\prod_P(b_P+\Delta)-\prod_P b_P
 \le\prod_P(q_P+\Delta)-\prod_P q_P=Q'-Q,
\]
by monotonicity in each nonnegative variable. The constant term of each
real truncation is one, so independence gives the means in \eqref{cloudmaj}.
We have
\[
 \sum_P k_P\log P
 \ll_{\sigma,D} N a^{1-\sigma/2}\log(2/a)+N^{\sigma/2}\ell^2 .
\]
This follows from $m_P\ll P/\log P$ and geometric summation. The
logarithm of the coefficient norm is at most
$O_{\sigma,D}(a\log(2/a)n)+o(n)$ by the same estimate, splitting at
$\sqrt N$ if needed. Decreasing $a$ proves both assertions on sizes.
In the proof we also require $a<10^{-5}$.

\subsection{A comparison lemma for the other primes}\label{cloudlarge}
Let $U=\sum_{aN<p\le y}U_p(\theta_p)$ be any complex polynomial
with centred local terms, using only the harmonics $p^m\le y$ and
satisfying
\[
 \sum_{p>aN}\|U_p\|_\infty^2\le\rho^2 n,\qquad \|U\|_1\le y^2 .
\]
For any sufficiently small fixed $\theta>0$, $\rho>0$ may be chosen
so small that the event $|U|>\theta n$ has probability $\le e^{-100 n}$
in both averages. Moreover if $\mathcal B$ is any arithmetic event with
complement of probability $\le e^{-80n}$ and $\Re U\le n$ on $\mathcal B$,
then for each small-prime polynomial $P$ as in Section~\ref{cloudenv},
\begin{equation}\label{cloudlemma}
 \Ex[\ind_{\mathcal B} P e^U]=(\E P)(\E e^U)+O(e^{-10n}).
\end{equation}
The upper bound on $\theta$ depends only on $B$.

Indeed choose $k=\lfloor n/(100B)\rfloor$.
By independence the real and imaginary parts of $U$ have model
exponential moments at real $t$ bounded by $\exp(t^2\rho^2n/2)$.
Use convexity for each centred summand bounded by its supremum norm.
Gaussian tail integration gives
$\E |U|^{2k}\le (Ck\rho^2 n)^k$.
By \eqref{cloudorth} the arithmetic moment differs by $\ll X^{-7/10}$
since $y^{2k}\le X^{1/50}$ and $y^{4k}\le X^{1/25}$.
Markov proves the two tail estimates on choosing $\rho$ small enough.

Put $R_k(U)=\sum_{j=0}^k U^j/j!$.
On $|U|\le\theta n$ its error is at most
$e^{\theta n}(e\theta n/(k+1))^{k+1}\le e^{-100n}$
if $\theta+(100B)^{-1}\log(100Be\theta)<-101$. Also
$\E(|R_k(U)|^2+|e^U|^2)\le 2\E e^{2|U|}\le8 e^{4\rho^2 n}$
by summing the four sign choices of $2\Re U\pm2\Im U$ and their
negatives. By \eqref{cloudorth} the arithmetic second moment of
$R_k(U)$ satisfies the same bound up to $O(X^{-7/10})$.
Use Cauchy--Schwarz off the good sets for the polynomial, the bound
$\Re U\le n$ on $\mathcal B$ for the arithmetic exponential, and the
model second moment for the model exponential. As $\|P\|_1\le e^n$,
replacing the exponentials by $R_k$ and removing the restrictions costs
$O(e^{-10n})$. Finally \eqref{cloudorth} applies to $P R_k(U)$, of
length $\le X^{1/50}$ and coefficient norm $\le e^n X^{1/50}$.
This proves \eqref{cloudlemma}.

\head{Application near zero.}
Take $\theta,\rho$ in the indicated order and fix $b_\sigma>0$ small
enough in terms of $\sigma,D,a,\rho$. For $r\le b_\sigma N^\sigma$,
$U=zL$ satisfies the hypotheses for $|u|\le Dr$ since
$r^2\sum_{p>aN}p^{-2\sigma}\ll_{\sigma,a}b_\sigma^2 n$.
Let $\mathcal A=\{|r L|\le\theta n\}$. Then
$\Px(\mathcal A^c)\le e^{-100n}$ with the full average convention.
By \eqref{cloudmaj} and \eqref{cloudlemma},
\begin{equation}\label{cloudnear}
 \mu(u):=\frac{\Ex[\ind_{\mathcal A} e^{zS}]}{M_0 M_1}
 =\frac{\E e^{zS}}{M_0M_1}+O(N^{-34}),\qquad |u|\le Dr .
\end{equation}
Indeed use $P_z$ for the comparison and $Q'-Q$ at $r$ for the error.
All constants here are fixed with $D=1000$ unless otherwise indicated.

\subsection{Many small, separated translations}\label{cloudshifts}
Suppose $\beta N^\sigma\le r\le b_\sigma N^\sigma$ with $\beta>0$
fixed. The translations may depend on $M,\beta$ and act by
multiplication by a character $\chi'$ or by a shift $|h|\le T^{1/2}$.
For the multipliers $g_p=\chi'(p)$ or $p^{-ih}$, put $u_p=r p^{-\sigma}$
and use the pseudometric
\[
 d(g,g')^2=\sum_{aN<p\le y} u_p^2 |g_p-g_p'|^2 .
\]
For every fixed $C>1$ and every fixed $\delta>0$ we claim that there
exist a radius $R$ and $m=\lceil e^{100 R^2}\rceil$ translations
$g_j$ for which
\begin{align}
 \log N\le R^2\le n/1000,\qquad
 d(g_j,1)&\le R,\qquad d(g_j,g_k)>R/2\quad(j\ne k),\label{cloudmetric}\\
 |g_{j,p}-1|&\le N^{-10}\quad(p\le aN),\notag\\
 |g_{j,p}-1|&\le\delta\quad(aN<p\le CN).\label{cloudprotect}
\end{align}

\head{A small ball occupies exponentially little measure.}
Use all characters or a uniform height in $[0,T^{1/2}]$ as the ambient
probability space for choosing translations. A ball of radius
$2\sqrt{\log N}$ with centre $g'$ from this space has probability at
most $e^{-N/40}$. In fact take $\mathcal P$ to be the primes between
$N^{3/2}$ and $2N^{3/2}$, and put $J=\#\mathcal P$. On the ball
\[
 \sum_{p\in\mathcal P}|g_p-g'_p|^2\ll_{\beta,\sigma}
 N^\sigma\log N=o(J).
\]
Consequently $\big|\sum_{p\in\mathcal P}g_p\overline{g'_p}\big|\ge J/2$.
For $k=\lfloor N/(10\ell)\rfloor$ the $k$th power of this last sum
has length $\le X^{0.16}$. Its mean square is at most $2k!J^k$,
by orthogonality for characters and by integration for heights.
Indeed each normalised off-diagonal integral is $O(T^{-0.34})$
and there are at most $T^{0.16}$ distinct integers after collecting
coefficients, so Cauchy--Schwarz absorbs the error into the diagonal.
Markov now gives the asserted bound since
$2(4k/J)^k=\exp((-1/20+o(1))N)$.

\head{Finding a useful intermediate radius.}
Divide the circles at $p\le aN$ into arcs of length $\le N^{-10}$,
and those at $aN<p\le C'N$ into arcs of length $\le\delta'$.
Here $C'\ge C$ is large and $0<\delta'\le\delta$ small, both fixed.
Taking equal arcs with the least admissible number of subdivisions
on each circle gives at most
\[
 \exp\{(10a+o(1))N+O_{C',\delta'}(n)\}<e^{N/100}
\]
for large $N$. Every cell has diameter at most $\sqrt{n/1000}$
in our distance. Choose $C'$ first using
$\sum_{p>C'N}u_p^2\ll_\sigma n(C')^{1-2\sigma}$, then $\delta'$
using $\sum_{p>aN}u_p^2\ll_{\sigma,a}n$.
Choose a cell of probability at least $e^{-N/100}$.

Start with a ball of radius $R_0=\sqrt{n/1000}$ centred at a point
of the cell and covering the cell. At radius $R_j=2^{-j}R_0$
consider the part of the cell inside each current ball.
If it contains $\lceil e^{100R_j^2}\rceil$ points separated by
more than $R_j/2$, translate them by the inverse of that ball's centre.
As every centre is chosen in the original cell, the resulting
translations have all the properties \eqref{cloudmetric}--\eqref{cloudprotect}.
Otherwise a maximal separated set covers that part by at most
$e^{100R_j^2}$ balls of radius $R_j/2$ centred there.
If this process continued until the radius first dropped below
$\sqrt{\log N}$ it would cover the cell by at most
$\exp(100\sum_j R_j^2)\le e^{2n/15}$ small balls. Their total probability
would be $\le e^{-N/40+2n/15}$, a contradiction.
This proves the claim.

\subsection{High frequencies under the real tilt}\label{cloudhigh}
Write $L_j$ for $L$ at the translated point and $\Delta_j=L_j-L$.
We shall show that
\begin{equation}\label{cloudhighbound}
 |\mu(u)|\ll_M N^{-7}\qquad(Dr\le |u|\le Mr).
\end{equation}
For a pair of translations use
\[
 U_{jk}=r L+z\Delta_j+\overline z\Delta_k,\qquad z=r+iu .
\]
Write $\Delta_{j,p}$ for the summand of $\Delta_j$ at $p$.
For $p>aN$ we have
\[
 |h_p|\le 2p^{-\sigma},\qquad
 |h_p(\theta+\alpha)-h_p(\theta)|
 \le 2p^{-\sigma}|e^{i\alpha}-1|
\]
for large $N$, by summing the geometric series.
Thus the sum of squared local supremum norms for $U_{jk}$ is
\[
 \ll_{\sigma,a} b_\sigma^2 n+
 O_{\sigma,a}\big(M^2 b_\sigma^2 n
                   (\delta^2+C^{1-2\sigma})\big)
\]
by \eqref{cloudprotect}. Fix $b_\sigma$ using only
$\sigma,D=1000,a,\theta,\rho$ so the first term is $\le\rho^2 n/2$
and $u_p\le1/100$. For each fixed $M$, choose $C$ large and $\delta$
small so the second term is $\le\rho^2 n/2$ and
\[
 |u(\Delta_{j,p}-\Delta_{k,p})|
 \le4Mb_\sigma(a^{-\sigma}\delta+C^{-\sigma})\le1/4 .
\]
These choices work for all pairs and frequencies. The finite cosine
series gives coefficient norm $\le y^2$ for large $X$.

\head{A model estimate.}
For a single prime let $\E_r$ denote expectation with density
$e^{r h_p}/\E e^{r h_p}$ and put
\[
 A=r(\Delta_{j,p}+\Delta_{k,p}),\qquad
 B'=u(\Delta_{j,p}-\Delta_{k,p}).
\]
Translation invariance gives $\E_r e^{r\Delta_{j,p}}=1$, hence
$\E_r A\le0$. As $|A|\le 8u_p<1$,
\[
 \log\E_r e^A\le\E_r A^2
 \le 8u_p^2(|g_{j,p}-1|^2+|g_{k,p}-1|^2).
\]
The density after the further tilt by $e^A$ is at least $1/2$
relative to uniform measure, by the bounds on $u_p$ and $A$.
Thus the variance of $B'$ under this new density is at least half
its uniform variance, hence at least
$u^2p^{-2\sigma}|g_{j,p}-g_{k,p}|^2/4$ by the first harmonic.
Using two independent copies and $1-\cos x\ge x^2/4$ for $|x|\le1$
bounds the modulus of its characteristic function at one by
the exponential of minus one quarter of this variance.
Multiplying over the primes, we obtain
\begin{equation}\label{cloudpair}
 \frac{|\E e^{U_{jk}}|}{M_1}
 \le \exp\left\{16R^2-\frac{u^2}{16r^2}d(g_j,g_k)^2\right\}.
\end{equation}
For $j\ne k$ the exponent is at most
$(16-1000^2/64)R^2<-100R^2$ by \eqref{cloudmetric}.

\head{Averaging the translations.}
Write $\mathcal A_j$ for the translated event
$\{|rL_j|\le\theta n\}$ and
$\mathcal B=\mathcal A\cap\bigcap_{j=1}^m\mathcal A_j$.
Translation is exact for the full character average. For heights,
translation by $|h|\le T^{1/2}$ changes the average of a bounded
function by at most $2T^{-1/2}$ times its supremum.
In particular $\mathcal B^c$ has probability at most $e^{-80n}$,
since $m\le2e^{n/10}$. On $\mathcal A$ the normalised integrand in
\eqref{cloudnear} has modulus at most $e^{(1+\theta)n}$.
Thus restriction to $\mathcal B$ costs $O(e^{-20n})$,
including the boundary term $O(T^{-1/2}e^{(1+\theta)n})$ for heights.
For the protected primes, the change in $zS_0$ under each translation
is $O_M(N^{-8})$ by \eqref{cloudprotect} and the absolutely convergent local
power series. Replacing the translated $e^{zS_0}$ by the common
factor $e^{zS_0}$ therefore costs $O_M(N^{-8})$ after normalisation,
since the absolute mean on each translated good set is
$\mu(0)+O(e^{-20n})=1+o(1)$. By \eqref{cloudmaj} we get
\[
 |\mu(u)|\le\frac1{M_1}
  \Ex\left[\ind_{\mathcal B} Q
            \left|\frac1m\sum_j e^{z L_j}\right|\right]+O_M(N^{-8}).
\]
Cauchy--Schwarz bounds the square of the first term by
\[
 \frac{\Ex[\ind_{\mathcal B}Q e^{rL}]}{M_1}
 \frac1{m^2}\sum_{j,k}
 \frac{\Ex[\ind_{\mathcal B}Q e^{U_{jk}}]}{M_1}.
\]
The real parts in the second factor are bounded above by
$3\theta n$ on $\mathcal B$. Apply \eqref{cloudlemma} to every term
and use \eqref{cloudpair}. Averaging preserves the error bound
in \eqref{cloudlemma}. Since $m\ge e^{100R^2}$, the product is
\[
 \ll \frac{e^{16R^2}}m+e^{-100R^2}+e^{-10n}\ll N^{-40}.
\]
This proves \eqref{cloudhighbound}.

When $r=o(N^\sigma)$, take $D=M$ and a possibly smaller $a$
in Section~\ref{cloudenv}. For fixed $M$ the ratio $r/N^\sigma$
eventually meets the resulting bound, so \eqref{cloudnear} alone
covers $|u|\le Mr$.

\subsection{Smoothing and the two tails}\label{cloudend}
In this section all model prime factors are the full ones,
denoted by $H_p$. Write $\E_r$ for the tilted probability with
density $e^{rZ_0-\mathcal K(r)}$ in the full model. Put
\[
 x=r^{1/\sigma},\qquad l=x/\log x,\qquad w^2=\mathcal K''(r),
 \qquad I=rv-\mathcal K(r).
\]
Independence persists under this tilt by convergence of the product
of local exponential moments, locally uniformly in the exponent.
As $r\to\infty$,
\begin{equation}\label{cloudvariance}
 w^2\asymp_\sigma l/r^2,\qquad
 \sum_p\E_r|H_p-\E_r H_p|^3\ll_\sigma l/r^3,\qquad
 I\asymp_\sigma l .
\end{equation}
These estimates are \eqref{var} and its version for $-Y$.
The last assertion also follows from $I=\int_0^r t\mathcal K''(t)\dd t$.

\head{The tilted model has a local Gaussian limit.}
For real $u$ put $W=\max(r,|u|)^{1/\sigma}$. Then
\begin{equation}\label{cloudmodulus}
 \left|\E_r e^{iuZ_0}\right|
 \le \exp\left(-c_\sigma u^2 W^{1-2\sigma}/\log W\right).
\end{equation}
Use the primes $CW<p<2CW$ with a sufficiently large fixed $C$.
On each one the tilted density is bounded below and $|uH_p|\le1/4$.
The two-copy argument of Section~\ref{cloudhigh} and the prime number
theorem give the claim. By \eqref{cloudvariance} the sum of the
normalised third moments tends to zero, so the characteristic
functions of $(Z_0-v)/w$ converge pointwise to $e^{-t^2/2}$.
This follows also by Taylor expansion of each centred factor through
second order, since the largest normalised variance tends to zero.
For $|t|\le rw$ the bound \eqref{cloudmodulus} gives $e^{-c_\sigma t^2}$.
For $|t|>rw$ the integral of the modulus is
\[
 \ll w\int_r^\infty \exp(-c_\sigma u^{1/\sigma}/\log u)\dd u=o(1).
\]
Fourier inversion therefore gives a density for the tilted model
which is bounded by $O_\sigma(1/w)$ and satisfies
\[
 f_r(v+wy)=\frac{e^{-y^2/2}+o(1)}{w\sqrt{2\pi}}
\]
uniformly in $y$. For $|h|\ll_\sigma N^{-30}$ this implies
\begin{equation}\label{cloudtest}
 \E_r\big[e^{-r(Z_0-v)}\ind_{\{Z_0>v+h\}}\big]
 \sim \frac1{rw\sqrt{2\pi}} .
\end{equation}
Indeed substitute $s=r(Z_0-v)$ and use $rh=o(1)$, $rw\to\infty$
and dominated convergence. Taking $h=0$ and undoing the tilt proves
the model tail estimate.

\head{Transfer at the resolution of the saddle.}
Take an arbitrary sequence of admissible parameters with $v\to\infty$.
After extracting a subsequence we can suppose either $r=o(N^\sigma)$
or $r\ge\beta N^\sigma$ with a fixed $\beta>0$.
For every fixed $M>1000$ put a probability on the arithmetic values
of $S$ by weighting with $\ind_{\mathcal A} e^{rS}$ and normalising.
Write $F$ for its distribution function and $G$ for the tilted model
distribution function. By \eqref{cloudmodel}, \eqref{cloudnear},
\eqref{cloudhighbound} and \eqref{cloudmodulus},
\[
 \sup_{|u|\le Mr}
 \left|\frac{\mu(u)}{\mu(0)}-\E_r e^{iuZ_0}\right|\ll_M N^{-7}.
\]
In the second case the model bound on $Dr\le|u|\le Mr$ is
$e^{-c_{\sigma,\beta} n}$. In the first case the final paragraph of
Section~\ref{cloudhigh} applies on the whole interval. The auxiliary
cutoff $a$ may then depend on $M$, since the tail probability to be
estimated is independent of that cutoff.
The difference is also $\ll_\sigma N^2|u|$ by first absolute moments.
Indeed on $\mathcal A$ one has $|S|\ll_\sigma N+\theta n/r$,
and $|v|+w\ll_\sigma N^2$ by integrating \eqref{cloudvariance}.
Esseen's smoothing inequality, splitting the characteristic-function
integral at $N^{-20}$, now gives
\[
 \sup_y|F(y)-G(y)|\le\frac{C_\sigma}{Mrw}+O_M(N^{-6}).
\]
Here $C_\sigma$ is independent of $M$, since it depends only on the
density bound for the tilted model and the absolute smoothing constant.
The function $e^{-r(y-v)}\ind_{\{y>v+h\}}$ has total variation
$2e^{-rh}$. Hence \eqref{cloudtest} holds for the arithmetic tilt with
relative error $O_\sigma(1/M)+o_M(1)$, since $rw\ll_\sigma\sqrt n$.
Undo this tilt using $\mu(0)=1+O(N^{-34})$ and \eqref{cloudmodel}.
For the full arithmetic average the result is
\[
 \Px(\mathcal A,\ S>v+h)
 =\frac{e^{-I}}{rw\sqrt{2\pi}}
    \left(1+O_\sigma(1/M)+o_M(1)\right).
\]

Decrease $b_\sigma$ once more, independently of $M$, so that
$I\le n$ for all large $X$, by \eqref{cloudvariance} and monotonicity.
The losses from $\mathcal A^c$ and \eqref{cloudcut}, and the
$O(1/q)$ cost of deleting the principal character and restoring the
denominator $q-2$, are $o(e^{-I}/(rw))$. Apply the last display with
$h=\pm C_\sigma N^{-30}$ and use \eqref{cloudcut}. Letting $X\to\infty$
and then $M\to\infty$ proves \eqref{relative} on both types of
subsequence and hence uniformly.

\newpage

\section{Numerical margins at the endpoints}\label{checks}
\noindent \hyperref[app:code]{Appendix~A} gives the complete Python code for
the finite checks in Section~\ref{analytic} and for the bounds at
$\sigma=1$ and $\sigma=3/4$ proved below.
\par
\head{A numerical bound at one.}
Write $P(x)=-x\log x$. Integration by parts gives
\[
 1+c_0=\int_0^\infty (m(t)-\ind_{t\ge1})\,\frac{\dd t}t .
\]
For $t\le 2^{-20}$ use $m(t)\le t/2$ and monotonicity of $P$
on $[0,1/e]$. For $t\ge64$ use
$P(m(t))\le1-m(t)\le1/(2t)+1/t^2$.
Indeed $h(t)=1-1/(2t)-1/t^2$ satisfies $h(2)=1/2<m(2)$
by $I_1(2)>3/2$ and $I_0(2)<e$. At a first contact $t>2$
we would have $m'-h'=7/(4t^2)-2/t^3-1/t^4>0$.

For a reproducible finite estimate take $n=2048$, $d=(\log2)/n$,
$z_j=m(2^{j/n})$ and $E=1/128+1/8192$. Both sums below run over
$-20n\le j<6n$. Monotonicity of $m$ gives
\begin{align*}
 A_1&\le 1+2^{-21}(1+21\log2)+E+
 d\sum_j\max_{z_j\le x\le z_{j+1}}P(x)<2.31611,\\
 1+c_0&\ge d\sum_jz_j-6\log2-E>-0.08961.
\end{align*}
To check the final inequalities, use interval arithmetic with
$60$ decimal places and outward rounding. For each $\nu=0,1$
sum $(t/2)^{2h+\nu}/(h!(h+\nu)!)$ from $h=0$ to $180$,
adding twice the first omitted term to the upper bound only.
The subsequent ratios are below $0.04$.
Divide the bounds for $I_1$ by those for $I_0$.
For the maximum take the two endpoint values and include $1/e$
if the interval meets $1/e$. These estimates imply
\[
 1+c_0+\log(4/3)>0.198,\qquad 1/A_1>0.4317,\qquad 1+c_0-\log A_1>-0.930 .
\]

\head{The two constants at $\sigma=3/4$.}
Use the same grid, $t_j=2^{j/n}$ and
$w_j=3(t_j^{-1/3}-t_{j+1}^{-1/3})$. Write
$E'=3/(8\cdot256)+3/(7\cdot16384)$ for the integrated error above
$64$. Integration by parts, followed by lower and upper sums, gives
\begin{align*}
 G_0&=\tfrac34\int_0^\infty m(t)t^{-4/3}\dd t
 \ge\tfrac34\left(\sum_j w_j z_j+\tfrac34-E'\right)>2.4715,\\
 \int_0^\infty P(m(t))\,\frac{\dd t}{t^{4/3}}
 &\le\sum_j w_j\max_{z_j\le x\le z_{j+1}}P(x)
   +E'+\tfrac34\,2^{-40/3}(21\log 2+3/2)<1.9893 .
\end{align*}
Here the small tail uses $P(t/2)$. This gives $A_{3/4}<3.415$
by \eqref{costbound}. It remains to bound the integral in $B_{3/4}$.
Put $F(x)=\int_0^x (1-u^3)^{1/3}\dd u$ and $x=v^{2/3}$.
Substitution gives
\[
 h(v)=(vF(1)/F(x))^3,\qquad
 \frac{v h'(v)}{h(v)}=3-\frac{2x(1-v^2)^{1/3}}{F(x)} .
\]
\newpage
For $l=4096$ use $v_j=\sin(\pi j/(2l))$ and $x_j=v_j^{2/3}$.
The integrand in Section~\ref{power} is increasing. Bound $F(x)$
below by the right sum $F_-(x)$ through the last grid point
$\le x$, and above by the left sum $F_+(x)$ through the first
grid point $\ge x$, both with spacing $2^{-18}$. Thus
\[
 B_{3/4}\le\frac1{2l}\sum_{j=1}^l
 v_j\left(\frac{v_j F_+(1)}{F_-(x_j)}\right)^3
 \left(4-\frac{2x_j(1-v_j^2)^{1/3}}{F_+(x_j)}\right)<0.64681 .
\]
The last finite bound can be checked on a decimal grid with
$45$ places. Enclose cube roots between adjacent grid points by
cubing integers. For the sines use the first $36$ Taylor terms
with the alternating error, and the arctangent formula for $\pi$
from Section~\ref{analytic}. The final interval encloses $v_l=1$.
These bounds imply $c=4.78$ in Theorem~\ref{twothm} and permit
$3.15$ in Theorem~\ref{typthm} since
\[
 (4/0.647)^{1/4}(2.4715/(3/4)^2)^{3/4}>4.78,\qquad
 (4/3.415)^{1/4}(2.4715/(3/4)^2)^{3/4}>3.15 .
\]

\head{Comparison of the strip endpoints.}
The first column of constants uses the elementary bound from
Section~\ref{power}. Both it and Theorem~\ref{twothm} use the scale
$(\log X)^{1-\sigma}/\log_2 X$. Theorem~\ref{typthm} uses
$(\log q)^{1-\sigma}/(\log_2 q)^\sigma$. The entries are limiting values.
\begin{center}
\begin{tabular}{@{}crrr@{}}
\toprule
$\sigma$ & Elementary bound & Theorem~\ref{twothm} & Theorem~\ref{typthm} \\
\midrule
$3/5$ &4.3747&4.4344&1.6520\\
$2/3$ &4.1441&4.2451&2.1644\\
$3/4$ &4.6122&4.7865&3.1576\\
$4/5$ &5.4278&5.5959&4.1466\\
$9/10$&10.2597&10.3196&9.1142\\
\bottomrule
\end{tabular}
\end{center}

\clearpage
\appendix
\phantomsection
\section*{Appendix A. Python verification of the numerical bounds}
\label{app:code}
\addcontentsline{toc}{section}{Appendix A. Python verification of the numerical bounds}
\markboth{Appendix A. Numerical verification}{}
\noindent The code below verifies the polynomial inequalities and three integrals
in Section~\ref{analytic}, then the bounds for $B_{3/4}$, $A_1$, $1+c_0$,
$G_0$ at $\sigma=3/4$ and $A_{3/4}$ in Section~\ref{checks}.
The assertions use integers, rational numbers and outward bounds.
The printed decimals are for reference.

To preserve indentation, copy the lines between the two \texttt{lstlisting}
delimiters in the \LaTeX{} source into \texttt{Verify\_Two\_Tails.py}.
Run \texttt{python3 Verify\_Two\_Tails.py} with Python 3.10 or later and
assertions enabled. Only the standard library is required.
A successful run ends with \texttt{All endpoint checks passed.}

\begin{lstlisting}[style=verification]
"""Checks for Two_Tails_Endpoints.tex, Sections 8 and 21.

Use Python 3.10 or later with its standard library. Run without -O.
The comparisons use integers, fractions or outward bounds. The printed
floating point values are provided for orientation only. The script
checks finite numerical estimates, not the surrounding analytic proof.
"""
from fractions import Fraction as F

if not __debug__:
    raise RuntimeError("Run without Python optimisation to enable the checks.")


def degree_estimates():
    """Convert the Chebyshev coefficients to rational Bernstein bounds and integrate
    the three polynomials exactly up to the interval for pi."""
    from math import comb, lcm, factorial
    from fractions import Fraction as F

    def add(a, b):
        return [(a[i] if i < len(a) else 0) + (b[i] if i < len(b) else 0) for i in range(max(len(a), len(b)))]

    def sm(a, k):
        return [v * k for v in a]

    def mul(a, b):
        c = [0] * (len(a) + len(b) - 1)
        for i, x in enumerate(a):
            for j, y in enumerate(b):
                c[i + j] += x * y
        return c
    coef = [639011, 39585, -163778, -64150, 18844, 31170, 11184, -5274, -8296, -3718, 860, 2314, 1410, 33, -679, -634, -265, 33, 120, 56, -41]
    t = [1]
    u = [-1, 2]
    p = [0]
    for a in coef:
        p = add(p, sm(t, a))
        t, u = (u, add(mul(u, [-2, 4]), sm(t, -1)))
    pd = [(i + 1) * a for i, a in enumerate(p[1:])]
    assert p[0] == 498955
    M = 10 ** 6
    r = [M ** 3]
    r = add(r, sm(mul(p, [2, -1, 1]), -M ** 2))
    r = add(r, sm(mul(mul(p, p), [0, -3, 2, 1]), -M))
    r = add(r, sm(mul(mul(p, p), mul(p, [0, 0, 1, -2, 1])), -2))
    r = add(r, sm(mul(pd, [0, 1, -2, 1]), -M ** 2))

    def bern(poly, m, N=256):
        d = len(poly) - 1
        L = lcm(*(comb(d, i) for i in range(d + 1)))
        minval = m * L * N ** d
        arg = None
        a = [v * N ** (d - i) for i, v in enumerate(poly)]
        for i in range(N):
            b = [sum((a[h] * comb(h, j) * i ** (h - j) for h in range(j, d + 1))) * (L // comb(d, j)) for j in range(d + 1)]
            for k in range(d + 1):
                v = sum((b[j] * comb(k, j) for j in range(k + 1)))
                if v < minval:
                    minval = v
                    arg = (i, k)
        print('Bernstein minimum of degree', d, 'at', arg, 'is', minval / (m * L * N ** d))
        assert minval * 100000 > {0: 770, 1: 1440, 2: 100, 3: 15}[bound_number] * m * L * N ** d
    for bound_number, (poly, m) in enumerate([(add(p, [-490000]), M), (add(sm(p, -1), [900000]), M), (add(sm(pd, -1), [760000]), M), (r, M ** 3)]):
        bern(poly, m)
    D = lcm(*range(1, 22)) * M
    Q = {(j - k, k): v * (D // M // (j + 1)) for j, v in enumerate(p) for k in range(j + 1)}
    P = {(j + 1, 0): v * (D // M // (j + 1)) for j, v in enumerate(p)}
    P.update({(0, j + 1): -v * (D // M // (j + 1)) for j, v in enumerate(p)})

    def mul2(U, V):
        W = {}
        for (i, j), a in U.items():
            for (k, l), b in V.items():
                W[i + k, j + l] = W.get((i + k, j + l), 0) + a * b
        return W
    J = Q
    A = {}
    for n in range(1, 5):
        for (i, j), a in J.items():
            A[i, j + 1] = A.get((i, j + 1), 0) + a * (24 // factorial(n)) * D ** (4 - n)
        J = mul2(J, P)
    N = max((i + j for i, j in A.keys()))
    assert N == 84
    B0 = [0] * (N + 1)
    B1 = B0.copy()
    for (i, j), a in A.items():
        B0[i] += a * 4 ** N
        for h in range(j):
            B1[i + h] -= a * comb(2 * h, h) * 4 ** (N - h)
    L = 24 * D ** 4 * 4 ** N

    def atan(q):
        return sum((F((-1) ** j, (2 * j + 1) * q ** (2 * j + 1)) for j in range(300)))
    pi = 16 * atan(5) - 4 * atan(239)
    pil = F(int(pi * 10 ** 300) - 1, 10 ** 300)
    piu = pil + F(3, 10 ** 300)

    def integrate(a, k, denom=L):
        v = [F(1), F(1, 4), F(2, 3), F(3, 16), F(8, 15)][k]
        tot = 0
        for j, b in enumerate(a):
            tot += b * v
            v *= F(2 * j + 1, 2 * j + k + 3)
        v = tot / denom
        r = [v * (pil if k % 2 else 1), v * (piu if k % 2 else 1)]
        return (min(r), max(r))
    for k in range(2):
        for i in range(2):
            u = integrate(B0, k)[i] + integrate(B1, k + 1)[i]
            print('Integral of r^%d times B' % k, float(u))
            assert F(15898, 100000) < u < F(159, 1000) if not k else F(8834, 100000) < u < F(8835, 100000)
    for i in range(2):
        u = 0
        for j, b in enumerate([mul(B0, B0), sm(mul(B0, B1), 2), mul(B1, B1)]):
            for k, v in enumerate([1, 12, 36]):
                u += v * integrate(b, j + k, 36 * L ** 2)[i]
        print('Integral of the squared term', float(u))
        assert F(2352, 100000) < u < F(2353, 100000)
    return (pil, piu)

def cb(x):
    if x == 0:
        return 0
    y = 1 << (x.bit_length() + 2) // 3
    while True:
        z = (2 * y + x // (y * y)) // 3
        if z >= y:
            break
        y = z
    assert y ** 3 <= x < (y + 1) ** 3
    return y


def strip_estimate(pil, piu):
    """Bound the increasing integrand by a right sum. In the sine series the argument
    is in [0, pi/2]. The error per rounded term is bounded by three units (the
    ratio is at most 0.42). The 500-unit margin also covers the argument and
    truncation errors."""
    U = 10 ** 45
    p = 3141592653589793238462643383279502884197169399
    assert p <= pil * U <= piu * U < p + 1
    n = 2 ** 18
    lo = [0]
    hi = [0]
    for j in range(n + 1):
        d = cb(U ** 3 * (n ** 3 - j ** 3) // n ** 3)
        if j > 0:
            lo.append(lo[-1] + d)
        if j < n:
            hi.append(hi[-1] + d + 1)
    m = 4096
    out = 0
    for j in range(1, m + 1):
        x = p * j // (2 * m)
        s = 0
        term = x
        for k in range(36):
            s += (-1) ** k * term
            term = term * x * x // ((2 * k + 2) * (2 * k + 3) * U * U)
        v = max(0, s - 500)
        w = min(U, s + 500)
        t = cb(v * v * U)
        T = cb(w * w * U) + 1
        bottom = lo[n * t // U]
        top = hi[min(n, (n * T + U - 1) // U)]
        h = (w * hi[-1]) ** 3 // (bottom ** 3 * U ** 2) + 1
        d = 3 * U - 2 * t * cb((U * U - w * w) * U) * n // top
        out += w * h * (U + d)
    print('B upper', out / (U ** 3 * 2 * m))
    assert out * 100000 < 64681 * (U ** 3 * 2 * m)
    return F(out, U ** 3 * 2 * m)


def euler_estimates(bs):
    """Use adjacent 60-place bounds for the Bessel sums and grid points. Decimal
    logarithms are correctly rounded to 85 significant digits before
    truncation. The two-unit margin covers both errors. The grid ratio and the
    reciprocal of e are independently bracketed using integers."""
    from decimal import Decimal, localcontext
    from math import factorial
    D = 10 ** 60
    n = 2048

    def upward(a, b):
        return -(-a // b)

    def log_bounds(x):
        with localcontext() as context:
            context.prec = 85
            v = int((Decimal(x) / D).ln() * D)
        return (v - 2, v + 2)
    with localcontext() as context:
        context.prec = 85
        w = int(Decimal(2) ** (Decimal(1) / n) * D)
        e = int(Decimal(-1).exp() * D)
    assert w ** n <= 2 * D ** n < (w + 1) ** n
    assert sum((factorial(100) // factorial(i) for i in range(101))) * (e + 2) > factorial(100) * D
    assert (sum((factorial(100) // factorial(i) for i in range(101))) + 1) * (e - 2) < factorial(100) * D

    def bessel(tl, th, nu):
        l, h = (D, D) if nu == 0 else (tl // 2, upward(th, 2))
        a, b = (l, h)
        tl2, th2 = (tl * tl // (4 * D), upward(th * th, 4 * D))
        for j in range(1, 182):
            den = D * j * (j + nu)
            l = l * tl2 // den
            h = upward(h * th2, den)
            if j == 181:
                b += 2 * h
            else:
                a += l
                b += h
        return (a, b)

    def mean(tl, th):
        a, b = bessel(tl, th, 0)
        c, d = bessel(tl, th, 1)
        return (c * D // b, upward(d * D, a))

    def P(lo, hi):
        return upward(-hi * log_bounds(lo)[0], D)
    tl = th = D // 2 ** 20
    l, h = mean(tl, th)
    p = P(l, h)
    sumA = sumB = 0
    sumG = sumP = 0
    w3 = cb(w * D * D)
    assert (w3 + 1) ** 3 >= (w + 1) * D ** 2
    al = cb(D ** 3 * 2 ** 20)
    ah = al + 1
    for j in range(-20 * n, 6 * n):
        tl = tl * w // D
        th = upward(th * (w + 1), D)
        u, v = mean(tl, th)
        q = P(u, v)
        sumA += max(p, q, e + 2 if l <= e + 2 and v >= e - 2 else 0)
        sumB += l
        bl = al * D // (w3 + 1)
        bh = upward(ah * D, w3)
        sumG += 3 * (al - bh) * l // D
        sumP += upward(3 * (ah - bl) * max(p, q, e + 2 if l <= e + 2 and v >= e - 2 else 0), D)
        al, ah = (bl, bh)
        l, h, p = (u, v, q)
    loglo, loghi = log_bounds(2 * D)
    tail = D // 128 + D // 8192
    A = D + tail + upward(D + 21 * loghi, 2 ** 21) + upward(sumA * loghi, D * n)
    B = sumB * loglo // (D * n) - 6 * loghi - tail
    print('Upper bound for A_1 and lower bound for 1+c_0', A / D, B / D)
    print('Lower bounds for 1+c_0-log A_1 and 1/A_1', (B - log_bounds(A)[1]) / D, D / A)
    assert (B + log_bounds(4 * D // 3)[0]) * 1000 > 198 * D
    assert A * 10 ** 5 < 231611 * D
    assert B * 10 ** 5 > -8961 * D
    assert (B - log_bounds(A)[1]) * 1000 > -930 * D
    assert 10000 * D > 4317 * A
    from fractions import Fraction as F
    tail = F(3, 8 * 256) + F(3, 7 * 16384)
    lg = F(sumG, D) + F(3, 4) - tail
    up = F(sumP, D) + tail + F(3 * (cb(D ** 3 * 2 ** 20) + 1), 4 * D * 2 ** 20) * (F(21 * loghi, D) + F(3, 2))
    print('Lower bound for G_0 and upper bound for the numerator correction', float(lg * 3 / 4), float(up))
    assert 3 * lg * 10000 > 24715 * 4 and up * 10000 < 19893
    G = lg * 3 / 4
    Astrip = 1 + 3 * up / G
    assert Astrip < F(3415, 1000)
    assert 4 / bs * (G / F(9, 16)) ** 3 > F(478, 100) ** 4
    assert 4 / Astrip * (G / F(9, 16)) ** 3 > F(315, 100) ** 4


if __name__ == "__main__":
    pi_lo, pi_hi = degree_estimates()
    upper = strip_estimate(pi_lo, pi_hi)
    euler_estimates(upper)
    print("All endpoint checks passed.")
\end{lstlisting}

\clearpage
\begingroup
\small
\renewcommand{\refname}{References}

\endgroup
\par\medskip
\pdfbookmark[1]{Author information}{authorinfo}
{\color{ink}\hrule height .4pt}
\begingroup
\small\raggedright\setlength{\parskip}{0pt}
\authorinfo{1}
\authorinfo{2}
\authorinfo{3}
\authorinfo{4}
\endgroup
\end{document}